\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6in,textheight=9in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\usepackage[hidelinks]{hyperref}

\newcommand{\E}{\mathbb{E}}
\definecolor{sea}{RGB}{0,96,101}
\definecolor{rust}{RGB}{159,65,27}
\newcommand{\form}{\mathcal{S}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle} 
\title{On a Multiplication Tensor\\Associated with a Probability Space}
\author{Scott R. Konzem}
\email{scott@scottkonzem.net}
\date{}
\dedicatory{\textup{Draft of January 1, 2027}}
\AddToHook{cmd/@setabstract/before}{\vspace{-10pt}}
\hypersetup{
  pdfauthor={Scott R. Konzem},
  pdftitle={On a Multiplication Tensor Associated with a Probability Space},
  pdfsubject={How the trilinear form of a probability space describes statistical observations and likelihood ratios},
  pdfkeywords={statistical multiplication tensor, orthogonal projection, conditional expectation, likelihood ratios, sufficiency, ancillarity, completeness}}
\thanks{The analysis and conclusions set forth
are those of the authors and do not indicate concurrence by the
Board of Governors of the Federal Reserve System or other members of its staff.}
\newcommand{\V}{\mathcal{V}}
\newcommand{\LR}{\mathcal{R}}
\newcommand{\lead}[1]{\textbf{#1}\enspace}
\newcounter{proposition}

\newcommand{\resulthead}[3]{%
  \leavevmode\refstepcounter{#1}\label{#1:#2}\lead{#3.}}
\newcommand{\comparison}[2]{%
  \leavevmode\refstepcounter{table}\label{tab:#1}%
  {\small\textsc{Table~\thetable.}\enspace #2\par}\nobreak\smallskip}
\newcommand{\gridfour}[6][]{%
\begin{tikzpicture}[x=1.17cm,y=.79cm,baseline=0cm]
#1
\draw[black!45] (0,0) rectangle (2,2) (0,1)--(2,1) (1,0)--(1,2);
\node at (.5,1.5) {$#3$}; \node at (1.5,1.5) {$#4$};
\node at (.5,.5) {$#5$}; \node at (1.5,.5) {$#6$};
\node[font=\small] at (1,-.55) {$#2$};
\end{tikzpicture}}
\newcommand{\hit}[2]{\fill[sea!18] (#1,#2) rectangle ++(1,1);}
\newcommand{\agreementgrid}[4][P(X=Y)]{%
\begin{tikzpicture}[x=1.03cm,y=.77cm,baseline=0cm]
\hit00\hit11
\draw[black!45] (0,0) rectangle (2,2) (0,1)--(2,1) (1,0)--(1,2);
\foreach \x/\y/\sign in {.5/1.5/+,1.5/.5/-}{
  \node at (\x,2.35) {$\sign$};
  \node at (-.29,\y) {$\sign$};
  \node[black!70] at (\x,-.47) {$\frac12$};
  \node[black!70] at (2.38,\y) {$\frac12$};
}
\node at (.5,1.5) {$#2$}; \node at (1.5,.5) {$#2$};
\node at (1.5,1.5) {$#3$}; \node at (.5,.5) {$#3$};
\node[font=\small] at (1,-1.38) {$#1=#4$};
\end{tikzpicture}}
\newcommand{\viewangle}[3]{%
\begin{tikzpicture}[scale=1.65,>=stealth,baseline=0cm]
\path[use as bounding box] (-.72,-.34) rectangle (1.04,1.48);
\draw[sea,thick] (#2:-.22)--(#2:1.27);
\draw[thick,->] (0,0)--(0,1) node[left] {$#3$};
\ifdim#2pt=0pt
 \draw (.11,0)--(.11,.11)--(0,.11);
\else\ifdim#2pt<90pt
 \coordinate (F) at (#2:{sin(#2)});
 \draw[sea,very thick,->] (0,0)--(F);
 \draw[rust,thick,dashed] (F)--(0,1);
 \fill[sea] (F) circle (.022);
\fi\fi
\fill (0,0) circle (.018);
\node[sea,above] at (#2:1.28) {$H_{#1}$};
\end{tikzpicture}}
\begin{document}
\begin{abstract}
The geometry of square-integrable random variables gives us a
familiar interpretation of conditional expectation as orthogonal
projection. Less familiar is the role of multiplication in this
geometry. An observer who knows two random variables knows their
product, a property that an arbitrary linear space of predictions
need not share.

We introduce the \emph{statistical multiplication tensor}
$\form_P(X,Y,Z)=\E_P[XYZ]$ and use it to develop geometric
interpretations of conditional expectation, independence,
sufficiency, ancillarity and completeness. Throughout the paper
we work with two random variables taking values $+1$ and $-1$.
Even in this small experiment we can see how multiplication
determines which linear spaces represent observations, how much
information a statistic preserves, and how a change of probability
measure alters the geometry.
\end{abstract}
\maketitle
\vspace{-1.96\baselineskip} 
\pagestyle{plain}
\raggedbottom

\section{The statistical multiplication tensor}

Let $(\Omega,\mathcal F,P)$ be a probability space. For real random variables $X,Y,Z$, define
\begin{equation}\label{eq:tensor}
                   \boxed{\form_P(X,Y,Z)=\E_P[XYZ]}
\end{equation}
whenever the product is integrable. We call $\form_P$ the \emph{statistical multiplication tensor}.

For $X,Y,XY,Z$ square-integrable,
\[
 \form_P(X,1,1)=\E_P X,\quad
 \form_P(X,Y,1)=\ip{X}{Y}_P,\quad
 \form_P(X,Y,Z)=\ip{XY}{Z}_P.
\]
The last identity gives the coefficient of $XY$ in any unit
direction $Z$. Knowing these coefficients determines the product.

\section{Multiplication and the algebra of events}\label{sec:events}
The construction reflects the role of multiplication in the definition
of information. A statistic that tells us whether each of two events occurred also tells us
whether they occurred together. For events $B,C$, \[
             \ind_{B\cap C}=\ind_B\ind_C.
\]
In the tensor this gives
$\form_P(\ind_B,\ind_C,1)=P(B\cap C)$.
Replacing $1$ by $Z$ gives the integral of $Z$ over the intersection.

Let $X,Y$ be independent fair signs on a probability space consisting
of four equally likely outcomes. Take $B=\{X=1\}$ and $C=\{Y=1\}$. In these diagrams the rows
give $X=1,-1$ from top to bottom and the columns give $Y=1,-1$ from
left to right.
\begin{center}
\gridfour[]{(X,Y)}{++}{+-}{-+}{--}\qquad
\gridfour[\hit01\hit11]{\ind_B}{1}{1}{0}{0}\quad
\raisebox{17pt}{$\times$}\quad
\gridfour[\hit01\hit00]{\ind_C}{1}{0}{1}{0}\quad
\raisebox{17pt}{$=$}\quad
\gridfour[\hit01]{\ind_{B\cap C}}{1}{0}{0}{0}
\end{center}
The top left square is the only one selected twice. It has probability
$1/4$, so
\[
 \form_P(\ind_B,\ind_C,1)=\tfrac14.
\]
We can also express the two indicators in terms of the signs themselves.
Since $\ind_B=(1+X)/2$ and $\ind_C=(1+Y)/2$, multiplying gives
\[
 \ind_{B\cap C}=\frac{1+X+Y+XY}{4}.
\]
The first three terms belong to $\V=\operatorname{span}\{1,X,Y\}$.
In the terminology of a balanced $2\times2$ factorial experiment,
$\V$ is the additive model. It includes the two main effects $X,Y$
and omits their interaction $XY$.
To locate the last term, take its inner products with the three generators.
Since $X^2=Y^2=1$ and the signs are independent with mean zero,
\[
 \E_P[XY]=0,\qquad \E_P[X^2Y]=\E_P[Y]=0,\qquad
 \E_P[XY^2]=\E_P[X]=0.
\]
Thus $XY$ is a unit vector perpendicular to $\V$. To find how much
of the intersection indicator lies in this direction, we replace
$1$ by $XY$ in the tensor. This gives
\[
 \form_P(\ind_B,\ind_C,XY)
 =\E_P[\ind_{B\cap C}XY]=\tfrac14,
\]
since $XY=1$ on the single selected outcome. Both indicators belong to
$\V$, yet their intersection indicator lies outside it.

Write $\Pi$ for orthogonal projection onto $\V$. The indicator splits
into its projection and the term along $XY$.
\begin{center}
\gridfour[\hit01]{\ind_{B\cap C}}{1}{0}{0}{0}\qquad
\raisebox{17pt}{$=$}\qquad
\gridfour[{\fill[rust!18] (1,0) rectangle (2,1);}]{(1+X+Y)/4}{\frac34}{\frac14}{\frac14}{\color{rust}-\frac14}\qquad
\raisebox{17pt}{$+$}\qquad
\gridfour{XY/4}{\frac14}{-\frac14}{-\frac14}{\frac14}
\end{center}
The projection of an indicator need not be a conditional probability. Here it takes the value $-1/4$ at $(-1,-1)$.

The residual $XY/4$ in the last array is positive where the signs
agree and negative where they disagree. Thus $\ind_{\{X=Y\}}=(1+XY)/2$.
\begin{center}
\gridfour[\hit01\hit10]{\ind_{\{X=Y\}}}{1}{0}{0}{1}\qquad
\raisebox{17pt}{$=$}\qquad
\gridfour{\Pi\ind_{\{X=Y\}}}{\frac12}{\frac12}{\frac12}{\frac12}\qquad
\raisebox{17pt}{$+$}\qquad
\gridfour{XY/2}{\frac12}{-\frac12}{-\frac12}{\frac12}
\end{center}
The projection gives $1/2$ at all four outcomes, even though it
preserves both signs.

Write $H_Z$ for the Hilbert space of square-integrable functions of a statistic $Z$,
identifying variables equal almost surely. If $\V=H_Z$, both $X$ and
$Y$ would be functions of $Z$. Comparing their values would decide
agreement with certainty. Its indicator would already lie in $H_Z$ and
projection would leave it unchanged.

In fact $\V$ generates all the information in the pair. For each
$x,y\in\{-1,1\}$ the same multiplication picks out one outcome,
\[
  \ind_{\{X=x,Y=y\}}=\tfrac14(1+xX)(1+yY).
\]
The four indicators span $H_{(X,Y)}$, so $1,X,Y,XY$ form an orthonormal
basis.\footnote{For the coefficients of products in such a basis, see
Attal, Deschamps and Pellegrini~\cite[Prop.~2.18]{adp} in the real case.
Evaluated on three score functions of a regular statistical model,
\eqref{eq:tensor} gives the Amari--Chentsov tensor~\cite{ay}.}

\newpage
\section{Sufficiency and orthogonal projection}\label{sec:sum}
Starting from the uniform law $P$, vary the probability $p$ of agreement, keeping both signs fair.
Each agreement has probability $p/2$ and each disagreement $(1-p)/2$.
Here are three choices of $p$ between zero and one.
\begin{center}
\begin{tabular}{@{}ccc@{}}
$P-\tfrac18XY$ & $P$ & $P+\tfrac18XY$\\
\agreementgrid[p]{\frac18}{\frac38}{\frac14} &
\agreementgrid[p]{\frac14}{\frac14}{\frac12} &
\agreementgrid[p]{\frac38}{\frac18}{\frac34}
\end{tabular}
\end{center}
At each step we add $1/8$ to each diagonal square and subtract $1/8$
from each shaded square. The tables differ only in the direction $XY$.

Observe only the sum $T=X+Y$. It is sufficient for this family. The two disagreements share a cell. Each agreement has its own.
\begin{center}
\gridfour[\hit00\hit11]{T}{2}{0}{0}{-2}\qquad
\gridfour[\hit00\hit11]{X}{1}{1}{-1}{-1}\qquad
\gridfour[\hit00\hit11]{\Pi_T X}{1}{0}{0}{-1}\qquad
\gridfour[\hit00\hit11]{\Pi_T(XY)}{1}{-1}{-1}{1}
\end{center}
For every $0<p<1$ the two outcomes with $T=0$ are equally
likely. Given $T=0$, the average of $X$ is therefore $(1-1)/2=0$.
The other two cells are singletons. The entire conditional law given $T$ is
therefore the same throughout the family. This is sufficiency. For projections we use $P$ and write
$\Pi_T W=\E_P[W\mid T]$. We have $\Pi_T X=T/2$.
The last array is $XY$ itself. The signs disagree exactly when $T=0$.

A function of $T$ assigns one number to each of its three cells.
Thus $H_T$ and our original space $\V=\operatorname{span}\{1,X,Y\}$
both have dimension three. Recall that $\Pi$ projects onto $\V$
and $\Pi_T$ projects onto $H_T$. In the orthonormal basis
$1,(X+Y)/\sqrt2,(X-Y)/\sqrt2,XY$ of $H_{(X,Y)}$, their projections
act as follows.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Direction & $1$ & $(X+Y)/\sqrt2$ & $(X-Y)/\sqrt2$ & $XY$\\
\midrule
$\Pi$ & keep & keep & keep & discard\\
$\Pi_T$ & keep & keep & discard & keep\\
\bottomrule
\end{tabular}
\end{center}
Both spaces contain $1$ and $X+Y$. Holding these directions fixed,
a quarter turn takes $\V$ to $H_T$. It rotates $(X-Y)/\sqrt2$,
which distinguishes the two equally likely orders of disagreement,
into $XY$, which distinguishes agreement from disagreement.

Both spaces contain $T$. Only $H_T$ contains its square.
\begin{center}
\gridfour[\hit00\hit11]{T}{2}{0}{0}{-2}\quad
\raisebox{17pt}{$\xrightarrow{\ \text{square}\ }$}\quad
\gridfour[\hit00\hit11]{T^2}{4}{0}{0}{4}\quad
\raisebox{17pt}{$\xrightarrow{\ \text{divide by 2, subtract 1}\ }$}\quad
\gridfour[\hit00\hit11]{XY}{1}{-1}{-1}{1}
\end{center}
Since $T^2=(X+Y)^2=2+2XY$, the direction acquired in the rotation
is precisely the one needed to represent $T^2$.

\newpage
\section{Statistics for data reduction}\label{sec:reduction}
Suppose we have room to record one of three symbols for each outcome.
The sum groups the two disagreements together. Recording $X$ alone
groups the outcomes by row and uses only two symbols.
We could use the third to distinguish the two outcomes when $X=-1$.
Accordingly, let $Z$ be zero whenever $X=1$ and equal to $Y$
otherwise.

In computing $Z$ we first inspect $X$. Only if $X=-1$ need we
inspect $Y$. We can express this branching operation by multiplication,
\[
 Z=\ind_{\{X=-1\}}Y=\frac{Y-XY}{2}.
\]
A comparison and an assignment have taken us outside the linear
span of $1,X,Y$. Squaring $Z$ tells us whether we inspected $Y$,
since $Z^2=\ind_{\{X=-1\}}$. Thus we recover $X=1-2Z^2$ on
every trial and know $XY$ half the time.

Recording $XY$ also uses two symbols. With the third symbol we can
distinguish the two agreements, as the sum $T=X+Y$ does, or the
two disagreements, as the difference $U=X-Y$ does.

Below each statistic we give the least squares prediction of $XY$ under
the uniform law $P$, that is, the orthogonal projection of $XY$ onto the space of functions of that statistic.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\gridfour{X}{1}{1}{-1}{-1} &
\gridfour[\hit01\hit11]{Z}{0}{0}{1}{-1} &
\gridfour[\hit00\hit11]{XY}{1}{-1}{-1}{1} &
\gridfour[\hit00\hit11]{T=X+Y}{2}{0}{0}{-2} &
\gridfour[\hit01\hit10]{U=X-Y}{0}{2}{-2}{0}\\[6pt]
\gridfour{\Pi_X(XY)}{0}{0}{0}{0} &
\gridfour[\hit01\hit11]{\Pi_Z(XY)}{0}{0}{-1}{1} &
\gridfour[\hit00\hit11]{\Pi_{XY}(XY)}{1}{-1}{-1}{1} &
\gridfour[\hit00\hit11]{\Pi_T(XY)}{1}{-1}{-1}{1} &
\gridfour[\hit01\hit10]{\Pi_U(XY)}{1}{-1}{-1}{1}
\end{tabular}
\end{center}
Given $X$ we have to average along each row. On both rows the
two signs of $XY$ cancel. Given $Z$ we average only on the top
row. Given either $T$ or $U$ we know $XY$ exactly, since
\[
              XY=T^2/2-1=1-U^2/2.
\]
Square the four entries of each prediction and take their average.
We obtain $0,1/2,1,1,1$. Since $XY$ has unit length, these are the
squared cosines of the angles between $XY$ and the five spaces.
\begin{center}
\begin{tabular}{@{}c@{}c@{}c@{}c@{}c@{}}
\viewangle{X}{0}{XY}&\viewangle{Z}{45}{XY}&
\viewangle{XY}{90}{XY}&\viewangle{T}{90}{XY}&\viewangle{U}{90}{XY}\\
$90^\circ$ & $45^\circ$ & $0^\circ$ & $0^\circ$ & $0^\circ$
\end{tabular}
\end{center}
In each diagram the vertical arrow is $XY$. The green line shows
the space of functions of the statistic in the plane of the
drawing. The dashed segment for $Z$ is the error in predicting $XY$.
It has the same length as the prediction.

\newpage
\section{Measuring the loss of information}\label{sec:loss}
Observing $X$ tells us nothing about $XY$. Observing $Z$ accounts
for half its squared length. To find the other half, subtract the
prediction from $XY$.
\begin{center}
\gridfour[\hit01\hit11]{XY}{1}{-1}{-1}{1}\,
\raisebox{17pt}{$-$}\,
\gridfour[\hit01\hit11]{\Pi_Z(XY)}{0}{0}{-1}{1}\,
\raisebox{17pt}{$=$}\,
\gridfour[\hit01\hit11]{XY-\Pi_Z(XY)}{1}{-1}{0}{0}\quad
\raisebox{17pt}{$\xrightarrow{\ \times\sqrt2\ }$}\quad
\gridfour[\hit01\hit11]{D_Z}{\sqrt2}{-\sqrt2}{0}{0}
\end{center}
Each square has probability $1/4$ under $P$, so the squared length
of the error is $(1+1+0+0)/4=1/2$. We write $D_Z$ for the direction
discarded by $Z$. Dividing the error by its length gives
\[
 D_Z=\sqrt2\bigl(XY-\Pi_Z(XY)\bigr).
\]
The error agrees with $Y$ on the top row and vanishes on the bottom
row. Since the indicator of the top row is $(1+X)/2$,
\[
 D_Z=\sqrt2\,\ind_{\{X=1\}}Y=\frac{Y+XY}{\sqrt2}.
\]
Every function of $Z$ takes the same value on the two shaded
squares. Its inner product with $D_Z$ therefore vanishes. Since
$H_Z$ has dimension three, $D_Z$ spans $H_Z^\perp$.

For $T$ and $U$ the prediction error is zero. We can still find the
discarded direction from the two squares that share a cell.
Put $\sqrt2$ on one of the two squares we group together
and $-\sqrt2$ on the other.
\begin{center}
\gridfour[\hit00\hit11]{T}{2}{0}{0}{-2}\quad
\gridfour[\hit00\hit11]{D_T}{0}{\sqrt2}{-\sqrt2}{0}
\qquad\qquad
\gridfour[\hit01\hit10]{U}{0}{2}{-2}{0}\quad
\gridfour[\hit01\hit10]{D_U}{\sqrt2}{0}{0}{-\sqrt2}
\end{center}
Each discarded direction is a normalized contrast between the two
outcomes the statistic combines. Reading across the two pairs of arrays gives
\[
 D_T=\frac{X-Y}{\sqrt2},\qquad D_U=\frac{X+Y}{\sqrt2}.
\]
To calculate $\form_P(X,Y,D_Z)$, multiply corresponding entries
of $XY$ and $D_Z$.
\begin{center}
\gridfour[\hit01\hit11]{XY}{1}{-1}{-1}{1}\quad
\raisebox{17pt}{$\times$}\quad
\gridfour[\hit01\hit11]{D_Z}{\sqrt2}{-\sqrt2}{0}{0}\quad
\raisebox{17pt}{$=$}\quad
\gridfour[\hit01\hit11]{XYD_Z}{\sqrt2}{\sqrt2}{0}{0}
\end{center}
Average the four entries with weight $1/4$ each,
\[
 \form_P(X,Y,D_Z)=\E_P[XYD_Z]
 =\tfrac14(\sqrt2+\sqrt2+0+0)=1/\sqrt2.
\]
We can also read off $1/\sqrt2$ as the coefficient of $XY$ in
$D_Z$. The corresponding coefficients in $D_T$ and $D_U$ are zero.
The distance from $XY$ to $H_Z$ is the length of the error. Since
the error lies along $D_Z$, we have
\[
 d(XY,H_Z)^2=\E_P[(XY-\Pi_Z(XY))^2]=\form_P(X,Y,D_Z)^2.
\]

\newpage
Observing $X$ alone groups the top two squares together and the
bottom two squares together. We can now put a unit vector on
each row.
\begin{center}
\gridfour{X}{1}{1}{-1}{-1}\qquad
\gridfour[\hit01\hit11]{D_1}{\sqrt2}{-\sqrt2}{0}{0}\qquad
\gridfour[\hit00\hit10]{D_2}{0}{0}{\sqrt2}{-\sqrt2}
\end{center}
The indicators of the two rows are $(1+X)/2$ and $(1-X)/2$, so
\[
 D_1=\frac{Y+XY}{\sqrt2},\qquad D_2=\frac{Y-XY}{\sqrt2}.
\]
These two vectors are perpendicular and each averages to zero on
both rows. They form an orthonormal basis of $H_X^\perp$. The
coefficients of $XY$ are
\[
 \form_P(X,Y,D_1)=1/\sqrt2,\qquad
 \form_P(X,Y,D_2)=-1/\sqrt2.
\]
By Pythagoras the squared distance is $1/2+1/2=1$.
Using the third value of $Z$ to distinguish the two outcomes on
the bottom row removes the second term. The first remains, since
$D_1=D_Z$.

The basis $Y,XY$ of $H_X^\perp$ gives the same squared error,
$0^2+1^2$, with all the error along $XY$.

More generally, let $Z$ be any statistic on a finite probability
space and let $D_1,\ldots,D_m$ be an orthonormal basis of
$H_Z^\perp$. The coefficient of the error $XY-\Pi_Z(XY)$ along
$D_j$ is $\ip{XY}{D_j}_P$, since $\Pi_Z(XY)$ is perpendicular to
$D_j$. Thus
\begin{equation}\label{eq:loss}
 \boxed{d(XY,H_Z)^2
 =\E_P[(XY-\Pi_Z(XY))^2]
 =\sum_{j=1}^m\form_P(X,Y,D_j)^2.}
\end{equation}

If we want to predict $X$ itself, we can replace $Y$ by $1$ in
\eqref{eq:loss}. For the statistic $Z$ that combines the top row, the errors
for $X,Y,XY$ are $0,1/2,1/2$, respectively. For the sum $T$ they are $1/2,1/2,0$.

In fact the three errors always add to $m$ on our four squares.
Each discarded direction contributes
\[
 \form_P(X,1,D_j)^2+\form_P(1,Y,D_j)^2+\form_P(X,Y,D_j)^2=1,
\]
since $X,Y,XY$ form an orthonormal basis of the centered functions.
Each discarded direction accounts for one residual degree of freedom.
The three squared coefficients tell us how it is divided among
the two main effects and their interaction.

For estimating the probability $p$ of agreement the distinction
between $Z$ and $T$ matters. Write $F_p$ for the joint law with
both margins fair. The score is the derivative with respect to $p$
of the log probability of the observed outcome. For an agreement
we differentiate $\log(p/2)$, giving $1/p$. For a disagreement
we get $-1/(1-p)$. At $p=1/2$ the score is therefore $2XY$.
Summing the probabilities within a cell $C$ before
differentiating gives
\[
 \left.\frac{d}{dp}\log F_p(C)\right|_{p=1/2}=2\E_P[XY\mid C].
\]
Fisher information is the squared length of the score. Thus the squared
cosines in Section~\ref{sec:reduction} give the fractions of information
retained at $p=1/2$. Observing $Z$ tells us $X$ exactly and retains half the information about $p$.
\newpage
\section{Approximate sufficiency}\label{sec:tie}

As long as both signs are fair, knowing whether they agree is
sufficient for estimating $p$. Either $T$ or $U$ will do. We can
leave the probability of agreement alone and change the probabilities
within each diagonal.

Of the three tables in Section~\ref{sec:sum}, keep $P-\tfrac18XY$
and the uniform law $P$ fixed. In the third
table, $P+\tfrac18XY$, move a little in the directions $X$ and $Y$ as well.
\begin{center}
\gridfour[\hit00\hit11]{P+\tfrac18XY}{.375}{.125}{.125}{.375}
\quad\raisebox{17pt}{$+$}\quad
\gridfour[\hit00\hit11]{.01X-.005Y}{+.005}{+.015}{-.015}{-.005}
\quad\raisebox{17pt}{$=$}\quad
\gridfour[\hit00\hit11]{Q}{.38}{.14}{.11}{.37}
\end{center}
The perturbation sums to zero on each diagonal. Agreement still
has probability $3/4$, but its two outcomes now have different
probabilities. So do the two disagreements.

The sum $T=X+Y$ still tells us whether the signs agree. Given a
disagreement, knowing which sign was positive now tells us something
more about the law. Under $P$ the chance that $X=1$ is $1/2$,
whereas under $Q$ it is $.14/.25=.56$. Thus the conditional mean
of $X$ on this cell is zero under $P$, whereas
\[
 \E_Q[X\mid T=0]=\frac{.14-.11}{.14+.11}=.12.
\]
The other two cells are singletons, so their predictions cannot
change.
\begin{center}
\gridfour[\hit00\hit11]{T}{2}{0}{0}{-2}\qquad
\gridfour[\hit00\hit11]{\E_P[X\mid T]}{1}{0}{0}{-1}\qquad
\gridfour[\hit00\hit11]{\E_Q[X\mid T]}{1}{.12}{.12}{-1}
\end{center}
The conditional law given $T=0$ now depends on which table we use, so the sum is no longer sufficient.

Try the difference $U=X-Y$. This time we average over the two
agreements. The conditional mean on the shaded squares changes
from zero to $(.38-.37)/(.38+.37)=1/75$.
\begin{center}
\gridfour[\hit01\hit10]{U}{0}{2}{-2}{0}\qquad
\gridfour[\hit01\hit10]{\E_P[X\mid U]}{0}{1}{-1}{0}\qquad
\gridfour[\hit01\hit10]{\E_Q[X\mid U]}{\frac1{75}}{1}{-1}{\frac1{75}}
\end{center}

To measure the loss, consider how well we can distinguish each law
from $P$. The law $P-\tfrac18XY$ has likelihood ratio $1-.50XY$, which
$T$, $U$ and $XY$ all preserve exactly. It remains to compare $Q$
with $P$. Dividing each entry of $Q$ by its probability
$1/4$ under $P$ gives
\[
 r=\frac{dQ}{dP}=1+.50XY+.04X-.02Y.
\]
\begin{center}
\begin{tikzpicture}[>=stealth,baseline=0cm]
\coordinate (A) at (0,0);
\coordinate (B) at (7.5,0);
\coordinate (C) at (7.5,{15*sqrt(.002)});
\fill[sea!7] (A)--(B)--(C)--cycle;
\draw[sea,thick,->] (A)--(B) node[midway,below] {$ .50XY $};
\draw[rust,thick,->] (B)--(C) node[midway,right] {$ .04X-.02Y $};
\draw[thick,->] (A)--(C) node[midway,above,sloped] {$r-1$};
\draw (7.36,0)--(7.36,.14)--(7.5,.14);
\end{tikzpicture}
\end{center}
The perpendicular sides have lengths $.50$ and $\sqrt{.04^2+.02^2}$. The angle
between $r-1$ and $XY$ is just over $5^\circ$.

Both $T$ and $U$ determine $XY$, so both projections leave the
horizontal side unchanged. They differ only in what they preserve
of $.04X-.02Y$.
\newpage
\section{The likelihood ratio of a statistic}\label{sec:ratio}

The observation $U=0$ has probability $.50$ under $P$ and $.75$
under $Q$. Its likelihood ratio is therefore $.75/.50=1.50$.
This is the average of the two likelihood ratios
$1.52$ and $1.48$. In general, for any cell $C$ of the partition induced by a statistic $Z$,
\[
 \frac{Q(C)}{P(C)}
 =\frac{\E_P[r\ind_C]}{P(C)}
 =\E_P[r\mid C].
\]
Thus the likelihood ratio based on $Z$ is the orthogonal projection
$\Pi_Z r$ of $r$ onto $H_Z$. The bars show $r$ on each square.
The horizontal strokes give the averages within cells.
\begin{center}
\begin{tikzpicture}[x=.85cm,y=1.5cm]
\foreach \shiftx/\lab/\a/\b/\c/\d in {
0/T/1.52/.50/.50/1.48,5/XY/1.50/.50/.50/1.50,10/U/1.50/.56/.44/1.50}{
\begin{scope}[shift={(\shiftx,0)}]
\foreach \i/\v/\sign in {0/1.52/++,1/.56/+-,2/.44/-+,3/1.48/--}{
\fill[sea!24] (\i+.1,0) rectangle (\i+.9,\v);
\node[below,font=\scriptsize] at (\i+.5,0) {$\sign$};
\node[above=1pt,font=\scriptsize] at (\i+.5,\v) {$\v$};}
\draw[black!55] (0,0)--(4,0);
\draw[black!60,dotted] (0,1)--(4,1);
\foreach \i/\v in {0/\a,1/\b,2/\c,3/\d}
 \draw[rust,very thick] (\i+.03,\v)--(\i+.97,\v);
\node at (2,-.47) {$\Pi_{\lab}r$};
\end{scope}}
\node[left,font=\small] at (0,1) {$1$};
\end{tikzpicture}
\end{center}
The discarded directions $D_T,D_U$ of Section~\ref{sec:loss} are perpendicular
to $XY$. The small changes in the margins give $r$ a component along
each. Replace $X,Y$ by $r,1$ in \eqref{eq:loss}. For any discarded
direction $D$ the coefficient is
\[
 \form_P(r,1,D)=\E_P[rD]=\E_Q[D].
\]
The contrast $D_T$ takes the values $\sqrt2$ and $-\sqrt2$ on
the two disagreements and vanishes elsewhere. Its mean under
$Q$ measures the imbalance between those two squares.
\begin{align*}
 \E_Q[D_T]&=\sqrt2\, (.14-.11)=.03\sqrt2,\\
 \E_Q[D_U]&=\sqrt2\, (.38-.37)=.01\sqrt2.
\end{align*}
These are the differences we used in Section~\ref{sec:tie} to calculate
the conditional means of $X$. There we divided each difference by
the probability of the shaded pair.

Squaring the two tensor coefficients gives the losses $.0018$ and $.0002$. Recording $XY$
discards both directions, so the losses add. Its projection
$\Pi_{XY}r=1+.50XY$ is the likelihood ratio for the original
third table.

With one symbol the ratio is $1$ everywhere. The squared distance
from $r$ to this constant prediction is
$\|r-1\|_P^2=.50^2+.04^2+.02^2=.252$. This is the Pearson divergence
of $Q$ from $P$. For any statistic $Z$, Pythagoras gives the lost divergence as
the squared prediction error,
\begin{equation}\label{eq:pearson}
 \|r-1\|_P^2-\|\Pi_Z r-1\|_P^2=\|r-\Pi_Z r\|_P^2.
\end{equation}
\begin{center}
\comparison{pearson}{Pearson divergence of $Q$ from $P$ retained by three statistics}
\begin{tabular}{@{}lrrr@{}}
\toprule
Statistic & Loss & Divergence retained & Fraction retained\\
\midrule
$XY$ & $.0020$ & $.2500$ & $99.21\%$\\
$T$ & $.0018$ & $.2502$ & $99.29\%$\\
$U$ & $.0002$ & $.2518$ & $99.92\%$\\
\bottomrule
\end{tabular}
\end{center}
Sufficiency requires the same conditional probabilities under $P$ and
$Q$ within each cell $C$. Thus each square in $C$ must have likelihood
ratio $Q(C)/P(C)$. All four ratios differ. A three-valued statistic
merges one pair, and a difference of $d$ between the two ratios costs
$d^2/8$ since the errors are $\pm d/2$. The closest pair, $1.52$ and
$1.48$, is the one merged by $U$.

\newpage
\section{Reconstructing the two signs}\label{sec:reconstruct}
\begingroup
\renewcommand{\gridfour}[6][]{%
\begin{tikzpicture}[x=1.07cm,y=.62cm,baseline=.62cm]
#1
\draw[black!45] (0,0) rectangle (2,2) (0,1)--(2,1) (1,0)--(1,2);
\node at (.5,1.5) {$#3$}; \node at (1.5,1.5) {$#4$};
\node at (.5,.5) {$#5$}; \node at (1.5,.5) {$#6$};
\node[font=\small] at (1,-.57) {$#2$};
\end{tikzpicture}}
\newcommand{\off}{\fill[sea!14] (0,0) rectangle (1,1) (1,1) rectangle (2,2);}
\newcommand{\diagshade}{\fill[sea!14] (0,1) rectangle (1,2) (1,0) rectangle (2,1);}
Suppose we observed only the sum $T=X+Y$ and would now like to
simulate a pair of signs. If $T=2$ we return $++$, and if $T=-2$
we return $--$. If $T=0$ we toss a fair coin to choose between
$+-$ and $-+$.

Under every law in the agreement family the two disagreements are
equally likely. Given $T=0$, a fair coin therefore reproduces their
conditional distribution exactly. We can simulate the joint law
without knowing the probability of agreement.

Under the perturbed law $Q$, the two disagreements
have probabilities $.14$ and $.11$. We observe $T=0$ with probability
$.25$, so the coin gives each disagreement probability $.125$.
If we observe the difference $U=X-Y$ instead, we toss the coin
on agreement and divide $.75$ equally between $++$ and $--$.
\begin{center}
\gridfour[\off]{\widehat Q_T}{.38}{.125}{.125}{.37}
\quad\raisebox{3pt}{$\xleftarrow{\ \text{split }T=0\ }$}\quad
\gridfour{Q}{.38}{.14}{.11}{.37}
\quad\raisebox{3pt}{$\xrightarrow{\ \text{split }U=0\ }$}\quad
\gridfour[\diagshade]{\widehat Q_U}{.375}{.14}{.11}{.375}
\end{center}
Subtract the simulated probabilities from the original ones.
In each case the error points along the direction we discarded.
\begin{center}
\gridfour[\off]{Q-\widehat Q_T}{0}{.015}{-.015}{0}
\quad\raisebox{3pt}{$=\dfrac{.015}{\sqrt2}$}\quad
\gridfour[\off]{D_T}{0}{\sqrt2}{-\sqrt2}{0}
\qquad
\gridfour[\diagshade]{Q-\widehat Q_U}{.005}{0}{0}{-.005}
\quad\raisebox{3pt}{$=\dfrac{.005}{\sqrt2}$}\quad
\gridfour[\diagshade]{D_U}{\sqrt2}{0}{0}{-\sqrt2}
\end{center}
The fair coin uses the conditional probabilities under the uniform law $P$.
For a statistic $Z$ and a square $\omega$ in one of its cells $C$,
we reach the cell with probability $Q(C)$ and draw $\omega$ with
probability $P(\omega)/P(C)$ once there. Dividing the product by
$P(\omega)$ gives the likelihood ratio of the simulated pair,
\[
 \boxed{\displaystyle
 \frac{\widehat Q_Z(\omega)}{P(\omega)}
 =\frac{Q(C)}{P(C)}=(\Pi_Z r)(\omega)},\qquad r=\frac{dQ}{dP}.
\]
Thus the horizontal strokes in Section~\ref{sec:ratio} give the likelihood ratios
of the pairs we can simulate.

Take the likelihood ratio for agreement alone, $r_*=1+.50XY$, as
the origin. By Section~\ref{sec:ratio},
$r-r_*=.03\sqrt2\,D_T+.01\sqrt2\,D_U$.
The horizontal axis is $D_T=U/\sqrt2$, the direction discarded by
$T$ and retained by $U$. The vertical axis is $D_U=T/\sqrt2$.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small]
\draw[black!55,->] (-.45,0)--(7.5,0) node[right] {$D_T$};
\draw[black!55,->] (0,-.35)--(0,2.85) node[above] {$D_U$};
\draw[sea,very thick,->] (0,0)--(6,0) node[below=3pt] {$\Pi_U r$};
\draw[sea,very thick,->] (0,0)--(0,2) node[left=3pt] {$\Pi_T r$};
\draw[thick,->] (0,0)--(6,2) node[above right] {$r$};
\draw[rust,thick,dashed,->] (6,2)--(0,2) node[midway,above] {$ .03\sqrt2 $};
\draw[rust,thick,dashed,->] (6,2)--(6,0) node[midway,right] {$ .01\sqrt2 $};
\draw[black!60] (5.8,0)--(5.8,.2)--(6,.2) (0,1.8)--(.2,1.8)--(.2,2);
\fill (0,0) circle (1.4pt) node[below left] {$r_*$};
\end{tikzpicture}
\end{center}
Simulating from $T$ removes the horizontal component. Simulating
from $U$ removes the vertical one. In either case the length of the
dashed segment is the tensor coefficient we calculated in Section~\ref{sec:ratio},
\[
 r-\Pi_Z r=\mathcal S_P(r,1,D_Z)\,D_Z,\qquad Z=T\ \text{or}\ U.
\]
\newpage
\newcommand{\toprow}{\fill[sea!15] (0,1) rectangle (2,2);}
\section{The original observation and its reconstruction}\label{sec:twodraws}
Suppose now that the original pair of signs is drawn under the
uniform law $P$. Reconstructing from the sum with a fair coin
reproduces this law exactly. We can also measure how closely the
reconstructed pair resembles the particular pair we observed.

Write $(X_1,Y_1)$ for the original pair and $(X_2,Y_2)$ for the
reconstruction. The sum identifies
the original pair half the time. The other half of the time the
sum is zero and a fair coin decides between $+-$ and $-+$.
Thus the reconstruction reproduces the original pair with probability
$1/2+(1/2)(1/2)=3/4$.

Consider the first sign alone. Both $X_1$ and $X_2$ are fair.
To calculate their correlation we need the probability that both
are positive. If $T=2$ this is certain. If $T=-2$ it is impossible.
Given $T=0$, the original pair has one chance in two of being $+-$,
and independently the coin has one chance in two of giving $+-$.
\par\smallskip{\centering
\gridfour[\off]{(X,Y)}{++}{+-}{-+}{--}\qquad
\gridfour[\off]{T}{2}{0}{0}{-2}\qquad
\gridfour[\off]{P(X_1=X_2=1\mid T)}{1}{1/4}{1/4}{0}
\par}\smallskip
The unshaded $++$ outcome contributes $1/4$. The two shaded
outcomes together contribute $\tfrac12\cdot\tfrac14=1/8$.
Thus $P(X_1=X_2=1)=3/8$.

The $1/4$ on each shaded square is the square of a prediction.
Write $q$ for the conditional probability that $X=1$ given $T$.
\par\smallskip{\centering
\gridfour[\off]{\ind_{\{X=1\}}}{1}{1}{0}{0}\quad
\raisebox{3pt}{$\xrightarrow{\ \text{average given }T\ }$}\quad
\gridfour[\off]{q}{1}{1/2}{1/2}{0}\quad
\raisebox{3pt}{$\xrightarrow{\ \text{square}\ }$}\quad
\gridfour[\off]{q^2}{1}{1/4}{1/4}{0}
\par}\smallskip
Given $T$, the original and reconstructed first signs are independent
and each is positive with probability $q$. Thus we squared $q$ before
averaging. Had we drawn a fresh sum for the second pair, the probability
would have been $(\E_P q)^2=1/4$.

Let $A_i$ indicate that $X_i=1$. The increase in the probability of two
positive signs is the covariance of these indicators,
\[
 \operatorname{Cov}(A_1,A_2)=\E_P[q^2]-(\E_P q)^2=\frac38-\frac14=\frac18.
\]
Each indicator has variance $1/4$, so their correlation is $1/2$.
Since $X_i=2A_i-1$, we also have $\operatorname{Corr}(X_1,X_2)=1/2$.

Given the sum, the original observation and its reconstruction
are two independent draws from the same cell. Interchanging them
leaves their joint distribution unchanged.

We could equally well hand the sum to two statisticians and ask
each to reconstruct the signs independently. Or one statistician
could reconstruct the signs today, retain only the sum, and reconstruct
them again tomorrow. With fresh coin tosses the joint law of the
two pairs is the same in all three cases.

From the two pairs alone we cannot tell which was the original.
We can nevertheless say exactly what was forgotten. When the signs
disagree, the sum gives no indication which sign was positive.
The discarded direction $D_T=(X-Y)/\sqrt2$ distinguishes just
these two possibilities.

If we observe only the sum on successive days, we cannot tell
whether the two signs have remained unchanged, exchanged places,
or been drawn afresh conditional on their sum.

\newpage
In Section~\ref{sec:loss} we found that the mean squared error in
predicting $X$ from $T$ is $1/2$. The other half of the squared length of $X$
is the correlation we have just calculated. Indeed,
\[
 \Pi_T X=2q-1,\qquad
 \|\Pi_T X\|_P^2=4\operatorname{Var}_P(q)=\frac12.
\]

With the law fixed we can reconstruct from any statistic by drawing
from the conditional distribution given its observed value.
Take $Z$ from Section~\ref{sec:reduction}. If $Z=0$, the original pair was in the
top row. Draw afresh from that row, giving the two outcomes equal
probability. Otherwise $Z$ identifies the original pair.
\begin{center}
\gridfour[\toprow]{Z}{0}{0}{1}{-1}\quad
\gridfour[\toprow]{XY}{1}{-1}{-1}{1}\quad
\raisebox{3pt}{$\longrightarrow$}\quad
\gridfour[\toprow]{M=\Pi_Z(XY)}{0}{0}{-1}{1}
\qquad\raisebox{-.84cm}{\viewangle{Z}{45}{XY}}
\end{center}
On the top row the products $X_1Y_1$ and $X_2Y_2$ are independent
fair signs. On the bottom row they are identical. Their expected
product is therefore $\tfrac12\cdot0+\tfrac12\cdot1=1/2$.

Again this is the squared length of the prediction. Since $XY-M$
is perpendicular to $M$,
\[
 \form_P(X,Y,M)=\ip{XY}{M}_P=\ip{M}{M}_P=\frac12.
\]
The same calculation works for any centered variable $F$ of unit
length. Write $F_1$ for its original value and $F_2$ for its value
on a reconstruction from $Z$. Since the reconstruction has the
original law, $F_2$ also has mean zero and variance one.
Both conditional means are $\Pi_Z F$. Conditional independence gives
\[
 \E[F_1F_2\mid Z]=\E[F_1\mid Z]\,\E[F_2\mid Z]=(\Pi_Z F)^2.
\]
Averaging over $Z$ gives
\[
 \boxed{\operatorname{Corr}(F_1,F_2)=\|\Pi_Z F\|_P^2
 =1-d(F,H_Z)^2.}
\]
Thus the squared cosine in each of our diagrams is a correlation
between an observation and its reconstruction. We can measure the error as
well. Expanding the square and using $\E[F_1^2]=\E[F_2^2]=1$ gives
\[
 \tfrac12\E[(F_1-F_2)^2]=1-\E[F_1F_2]=d(F,H_Z)^2.
\]

For example, if we condition on $X$ alone, then $X_1=X_2$.
The signs $Y_1,Y_2$ are independent fair signs, as are the products
$X_1Y_1,X_2Y_2$.
This gives the first row of Table~\ref{tab:recon}.
\begin{center}
\comparison{recon}{Correlations between the original observation and its reconstruction}
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Statistic retained & $X_1,X_2$ & $Y_1,Y_2$ & $X_1Y_1,X_2Y_2$ & Total\\
\midrule
$X$ & $1$ & $0$ & $0$ & $1$\\
$Z$ & $1$ & $1/2$ & $1/2$ & $2$\\
$XY$ & $0$ & $0$ & $1$ & $1$\\
$T=X+Y$ & $1/2$ & $1/2$ & $1$ & $2$\\
$U=X-Y$ & $1/2$ & $1/2$ & $1$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
In Section~\ref{sec:loss} the three squared errors added to the number of discarded
directions. Subtract each error from one. The three correlations add to
the number of retained directions perpendicular to the constants.
For the sum these are the directions of $X+Y$ and $XY$.
\newpage

The last two rows of Table~\ref{tab:recon} are identical. Even if we knew all three
correlations exactly, we could not tell whether the reconstruction used
the sum or the difference.

So far we have compared $X_1$ with $X_2$ and $Y_1$ with $Y_2$.
Consider instead $X_1$ and $Y_2$. Given the sum $T$, their predictions
agree. Given the difference $U$, they are opposite.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\gridfour[\off]{T}{2}{0}{0}{-2}&
\gridfour[\off]{\Pi_T X}{1}{0}{0}{-1}&
\gridfour[\off]{\Pi_T Y}{1}{0}{0}{-1}\\
\noalign{\vskip 12pt}
\gridfour[\diagshade]{U}{0}{2}{-2}{0}&
\gridfour[\diagshade]{\Pi_U X}{0}{1}{-1}{0}&
\gridfour[\diagshade]{\Pi_U Y}{0}{-1}{1}{0}
\end{tabular}
\end{center}
Multiply the last two arrays in each row and average. As before,
conditional independence lets us multiply the predictions. This time
we obtain an inner product,
\[
 \E[X_1Y_2]=
 \begin{cases}
 \langle\Pi_T X,\Pi_T Y\rangle_P=\phantom{-}1/2 &\text{sharing the sum},\\
 \langle\Pi_U X,\Pi_U Y\rangle_P=-1/2 &\text{sharing the difference}.
 \end{cases}
\]
Within either draw the two signs are independent. It is the correlation
between signs on \emph{different} draws that tells the sum from the difference.

We can distinguish the sum from the difference even without
calculating a correlation. Suppose the original pair is $--$. If we
reconstruct from the sum, the second pair must also be $--$.
If we reconstruct from the difference, it is equally likely to be
$++$ or $--$.
\begin{center}
\gridfour{\ind_{\{--\}}}{0}{0}{0}{1}\qquad
\gridfour[\off]{\Pi_T\ind_{\{++\}}}{1}{0}{0}{0}\qquad
\gridfour[\diagshade]{\Pi_U\ind_{\{++\}}}{1/2}{0}{0}{1/2}
\end{center}
Read the bottom right entry of each prediction. Multiplying by
$P(--)=1/4$ gives the probability of drawing $--$ followed by
$++$. It is zero for the sum and $1/8$ for the difference.

Knowing which pairs have positive probability in the joint law of
the two draws, we can recover the whole partition. Two outcomes
in different cells can never occur together on one trial. Any two
outcomes in the same cell can occur as the first and second draws.

To calculate the probability, write $B_1$ for the event that the
first draw belongs to $B$ and $C_2$ for the event that the second
belongs to $C$. Given the shared statistic $Z$ the draws are
independent, so
\[
 P(B_1\cap C_2)
 =\ip{\Pi_Z\ind_B}{\Pi_Z\ind_C}_P
 =\ip{\ind_B}{\Pi_Z\ind_C}_P.
\]
The last equality holds because the error in predicting $\ind_B$
is perpendicular to every function of $Z$. We could equally well
drop the projection on $\ind_C$. Thus the symmetry we observed on
interchanging the original and the reconstruction is the
self-adjointness of conditional expectation,
\[
 \ip{\ind_B}{\Pi_Z\ind_C}_P
 =\ip{\Pi_Z\ind_B}{\ind_C}_P.
\]
\newpage
\section{Conditional expectation and orthogonal projection}\label{sec:conditional}\label{sec:averaging}
We have already calculated another prediction of the indicator of
$++$. In Section~\ref{sec:events} we projected it onto $\operatorname{span}\{1,X,Y\}$.
Use that prediction in the same calculation.
\newcommand{\lowercell}{\fill[rust!14] (1,0) rectangle (2,1);}
\begin{center}
\gridfour[\lowercell]{\ind_{\{--\}}}{0}{0}{0}{1}\quad
\raisebox{3pt}{$\times$}\quad
\gridfour[\lowercell]{\Pi\ind_{\{++\}}}{3/4}{1/4}{1/4}{\color{rust}-1/4}\quad
\raisebox{3pt}{$=$}\quad
\gridfour[\lowercell]{\ind_{\{--\}}\Pi\ind_{\{++\}}}{0}{0}{0}{\color{rust}-1/4}
\end{center}
Averaging the last array gives $-1/16$. If $\Pi$ were conditional
expectation given some statistic, this would be the probability
of drawing $--$ followed by $++$.

There is another restriction on the two draws. Their common statistic
must have the same value on both. For example, when we reconstruct
from $T$, a toss can change which disagreement we see, but it cannot
change the sum.

If $T=0$ the two possible outcomes are $+-$ and $-+$. In averaging
a product $g(T)W$ over these outcomes we multiply both values of
$W$ by the same number $g(0)$,
\[
 \tfrac12\{g(0)W(+,-)+g(0)W(-,+)\}
 =g(0)\,\tfrac12\{W(+,-)+W(-,+)\}.
\]
The same reasoning applies in every cell. This is the rule of
\emph{taking out what is known}.

For bounded $g(Z)$ and integrable $W$,
\begin{equation}\label{eq:known}
 \E_P[g(Z)W\mid Z]=g(Z)\,\E_P[W\mid Z].
\end{equation}
Multiplication by a function of $Z$ commutes with conditioning on $Z$.

\endgroup
Take the residual $R=X-\Pi_T X$ for $W$. On the two disagreements
our prediction of $X$ is zero, so the errors are $1$ and $-1$.
\begin{center}
\gridfour[\hit00\hit11]{g(T)}{a}{b}{b}{c}\qquad
\raisebox{17pt}{$\times$}\qquad
\gridfour[\hit00\hit11]{R=X-\Pi_T X}{0}{1}{-1}{0}\qquad
\raisebox{17pt}{$=$}\qquad
\gridfour[\hit00\hit11]{g(T)R}{0}{b}{-b}{0}
\end{center}
Any function $g(T)$ takes the same value $b$ on the two shaded
squares. The errors still cancel after multiplication by $g(T)$.

\newpage
\newcommand{\variancecell}{\fill[rust!14] (1,0) rectangle (2,1);}
An event indicator is either zero or one, so $\ind_B^2=\ind_B$.
After observing $Z$ we may still be uncertain whether $B$
occurred. Write $p=P(B\mid Z)=\Pi_Z\ind_B$. In averaging
the squared prediction error given $Z$ we can take out $p$
and $p^2$, giving
\begin{equation}\label{eq:indicator-variance}
 \Pi_Z\big((\ind_B-p)^2\big)
 =\Pi_Z\ind_B-2p\,\Pi_Z\ind_B+p^2
 =p-p^2.
\end{equation}
This is the conditional variance of the indicator. It vanishes
precisely where $Z$ settles whether $B$ occurred.

For example, take $B$ to be agreement of the two signs and
let $Z$ be the statistic of Section~\ref{sec:reduction} that
combines the top row. Under the uniform law we have
\begin{center}
\gridfour[\hit01\hit11]{\ind_{\{X=Y\}}}{1}{0}{0}{1}\qquad
\gridfour[\hit01\hit11]{p}{1/2}{1/2}{0}{1}\qquad
\gridfour[\hit01\hit11]{p-p^2}{1/4}{1/4}{0}{0}
\end{center}
On the bottom row $Z$ tells us that the signs disagree on
the left and agree on the right. On the top row either answer is equally likely. Averaging
the last array gives $1/8$, a quarter of the mean squared error
in predicting $XY$ in Section~\ref{sec:loss}, since
$\ind_{\{X=Y\}}=(1+XY)/2$.

Now use the prediction of $++$ in Section~\ref{sec:events}.
Write $I=\ind_{\{++\}}$ and $p=\Pi I$, where $\Pi$ projects
onto $\operatorname{span}\{1,X,Y\}$. The error was $XY/4$.
Its square is constant, so projecting the square leaves it
unchanged.
\begin{center}
\gridfour[\variancecell]{p}{3/4}{1/4}{1/4}{-1/4}\qquad
\gridfour[\variancecell]{\Pi((I-p)^2)}{1/16}{1/16}{1/16}{1/16}\qquad
\gridfour[\variancecell]{p-p^2}{3/16}{3/16}{3/16}{\color{rust}-5/16}
\end{center}
The last entry would give a negative conditional variance.
Yet the two arrays on the right have exactly the same average,
$1/16$.

The equality of the averages follows from orthogonality alone.
For any indicator $I$ and any orthogonal projection $\Pi$
fixing $1$, put $p=\Pi I$. The error $I-p$ is perpendicular
to both $1$ and $p$. Thus
\[
 \E_P[(I-p)^2]=\E_P[I^2]-\E_P[p^2]=\E_P[p-p^2].
\]
When the squared error is square-integrable, projecting it leaves
this average unchanged.

We can see why the entries themselves could never agree in
the second example. Squaring $p=(1+X+Y)/4$ brings back the
interaction,
\[
 p^2=\frac{3+2X+2Y+2XY}{16},\qquad
 \form_P(p,p,XY)=\frac18.
\]
So $p-p^2$ lies outside the very space onto which we projected.
For \eqref{eq:indicator-variance} to hold, the space must
contain the square of the prediction. Requiring this for every event is enough to recover conditional
expectation (Appendix~B).

Suppose we are given only the mean squared errors. The indicators of $++$ and $--$ each
have mean squared error $1/16$. Their union is agreement,
with error $1/4$. For disjoint events with conditional probabilities $p_A,p_B$,
the conditional probability of their union is $p_A+p_B$.
Subtract the variance of its indicator given the observation
from the sum of the two conditional variances. We get $2p_Ap_B$,
which is nonnegative. Yet here
\[
                \tfrac1{16}+\tfrac1{16}-\tfrac14=-\tfrac18.
\]
Appendix~B shows that comparing the three errors for every
disjoint pair of events also characterizes conditional expectation.

\newpage
Under the uniform law $P$ on the four squares, $\Pi_T$ averages the
two disagreements and leaves the two agreements alone. The projection
$\Pi$ onto $\operatorname{span}\{1,X,Y\}$ discards the $XY$ component.
Both projections keep $T=X+Y$. Taking $T$ outside works for
$\Pi_T$, but $\Pi(T^2)=2$ whereas $T\Pi T=2+2XY$.

Now $\Pi$ also keeps $D=(X-Y)/\sqrt2$, the direction we turned
into $XY$ in Section~\ref{sec:sum}. If $\Pi$ were a conditional expectation
we could take $D$ outside as well. Write $J$ for the operator measuring
the error in taking out $D$. For any random variable $W$,
\[
                  JW=\Pi(DW)-D\Pi W.
\]
First take $W=D$. Squaring $D$ gives $2$ on the disagreements
and zero on the agreements. Thus $D^2=1-XY$ and $\Pi(D^2)=1$.
Projecting first gives $D\Pi D=D^2$.

\begingroup
\NewCommandCopy{\fullgrid}{\gridfour}
\renewcommand{\gridfour}[6][]{%
 \raisebox{-.62cm}{\fullgrid[\tikzset{x=.94cm,y=.62cm}#1]{#2}{#3}{#4}{#5}{#6}}}
\newcommand{\off}{\fill[sea!14] (0,0) rectangle (1,1) (1,1) rectangle (2,2);}
\newcommand{\all}{\fill[rust!10] (0,0) rectangle (2,2);}
\newcommand{\dg}[1]{\gridfour[\off]{#1}{0}{\sqrt2}{-\sqrt2}{0}}
\newcommand{\negativegrid}[1]{\gridfour[\off]{#1}{0}{-\sqrt2}{\sqrt2}{0}}
\newcommand{\ag}[1]{\gridfour[\all]{#1}{1}{-1}{-1}{1}}
\begin{center}
\begin{tabular}{@{}c@{\quad}c@{\quad}ccc@{\quad}c@{\quad}c@{}}
\small Input && \small Multiply first && \small Project first && \small Difference\\[5pt]
\dg{D}&$\longrightarrow$&
\gridfour{\Pi(D^2)}{1}{1}{1}{1}&$-$&
\gridfour[\off]{D\Pi D}{0}{2}{2}{0}&$=$&\ag{JD=XY}\\[9pt]\noalign{\vskip 8pt}
\ag{XY}&$\longrightarrow$&
\negativegrid{\Pi(D\,XY)}&$-$&
\gridfour{D\Pi(XY)}{0}{0}{0}{0}&$=$&\negativegrid{J(XY)=-D}
\end{tabular}
\end{center}
\endgroup
In the second row $XY$ is $-1$ wherever $D$ is nonzero. Multiplying
first gives $-D$, which $\Pi$ keeps. Projecting first gives zero.

\medskip
\noindent
\begin{minipage}[c]{.55\linewidth}
Read down the last column. The error in taking out $D$ turns
$D$ into $XY$, then $XY$ into $-D$. In the orthonormal basis
$D,XY$ of this plane the matrix of $J$ is
\[
                 \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
\end{minipage}\hfill
\begin{minipage}[c]{.42\linewidth}
\centering
\begin{tikzpicture}[>=Stealth,scale=1.28]
\draw[sea,very thick,->] (0,0)--(1.5,0) node[right] {$D$};
\draw[rust,very thick,->] (0,0)--(0,1.5) node[above] {$XY$};
\draw[sea,very thick,->] (0,0)--(-1.5,0) node[left] {$-D$};
\draw[thick,->] (6:1.14) arc(6:84:1.14) node[midway,above right] {$J$};
\draw[thick,->] (96:1.14) arc(96:174:1.14) node[midway,above left] {$J$};
\fill (0,0) circle (.028);
\end{tikzpicture}
\end{minipage}

\medskip
The two off-diagonal entries come from the same tensor coefficient,
\[
 \ip{JD}{XY}_P=-\form_P(D,D,XY)=1,\qquad
 \ip{J(XY)}{D}_P=\form_P(D,XY,D)=-1.
\]
The signs differ because $\Pi$ keeps $D$ and discards $XY$.
On the other two directions $J$ vanishes, since $\Pi D=D$ and $DT=0$.
Thus on the plane of $D$ and $XY$ the error in taking out $D$ is
exactly the quarter turn of Section~\ref{sec:sum}.

More generally, let $\Pi$ denote conditional expectation given any
statistic $Z$. Then $\Pi X$ is a function of $Z$, so we can take it
out of the conditional expectation of $Y\Pi X$. For $X\in L^2(P)$
and bounded $Y$ we obtain
\begin{equation}\label{eq:averaging}
                  \boxed{\Pi(Y\Pi X)=(\Pi Y)(\Pi X).}
\end{equation}

\newpage
We derived \eqref{eq:averaging} by conditioning on $Z$, but $Z$ has
disappeared from the equation.\footnote{To apply \eqref{eq:known} when $\Pi X$ is unbounded, truncate it at $\pm n$ and pass to the limit in $L^2(P)$. Both $Y$ and $\Pi Y$ are bounded.}

\medskip
\noindent\textbf{Theorem (Rota~\cite[Thm.~1]{rota}).}\enspace
\emph{An orthogonal projection $\Pi$ on $L^2(P)$ fixing $1$ is conditional
expectation given a sub-$\sigma$-algebra if \eqref{eq:averaging} holds
for every $X\in L^2(P)$ and bounded $Y$, with $(\Pi Y)(\Pi X)\in L^2(P)$.}\footnote{Bounding $\Pi X$ instead of $Y$ would let the projection onto the span of $1$ and a standard normal variable pass the test. The only bounded members of its range are constants.}

\medskip
We can recover the events on which we are conditioning. Up to null sets,
they are the events whose indicators the projection leaves unchanged,
$\mathcal G=\{B\in\mathcal F:\Pi\ind_B=\ind_B\}$.

Now suppose we are given only an orthogonal projection $\Pi$ on
the four squares, fixing $1$. If we can take out any member $U$
of its range $\V$, then for $V\in\V$ we have
$\Pi(UV)=U\Pi V=UV$. Thus products stay in $\V$.

Conversely, suppose products stay in $\V$. Let $R=W-\Pi W$ be the residual. For $U\in\V$ we have
\[
 UW=U\Pi W+UR.
\]
The first term belongs to $\V$. To see why the second is again
a residual, take its inner product with any $V\in\V$,
\begin{equation}\label{eq:residual}
 \ip{UR}{V}_P=\form_P(U,R,V)=\ip{R}{UV}_P.
\end{equation}
Since $UV$ belongs to $\V$, the last inner product vanishes.
Thus $\Pi(UW)=U\Pi W$.

We saw both sides of \eqref{eq:residual} in the quarter turn.
There $D^2$ had coefficient $-1$ along the discarded direction $XY$.
Hence $D(XY)$ had coefficient $-1$ along the retained direction $D$.

\medskip
\section{Sufficiency and ancillarity in the agreement family}
Under the uniform law $\Pi_T$ averages the two disagreements with equal
weights. The very same projection gives conditional expectation given
$T$ for every probability of agreement $0<p<1$ when the signs are fair.

Write $\theta=2p-1=\E_{F_p}[XY]$ and $P_\theta=F_p$, with
$-1<\theta<1$. Relative to the uniform law $P=P_0$, the two agreements
each acquire a factor $1+\theta$ and the two disagreements a factor
$1-\theta$.
\begin{center}
\gridfour[\hit00\hit11]{P}{\frac14}{\frac14}{\frac14}{\frac14}\qquad
\raisebox{17pt}{$\times$}\qquad
\gridfour[\hit00\hit11]{r_\theta}{1+\theta}{1-\theta}{1-\theta}{1+\theta}\qquad
\raisebox{17pt}{$=$}\qquad
\gridfour[\hit00\hit11]{P_\theta}{\frac{1+\theta}4}{\frac{1-\theta}4}{\frac{1-\theta}4}{\frac{1+\theta}4}
\end{center}
The likelihood ratio varies only in the direction $XY$ discarded by the projection of Section~\ref{sec:events},
\[
                        r_\theta=1+\theta XY.
\]
\newpage
To average $W$ within a cell of $T$ under $P_\theta$, multiply the
original weights by $r_\theta$ and divide by their new sum.
Since $XY=T^2/2-1$, the factor $r_\theta$ is a function of $T$.
By \eqref{eq:known} we can take it outside the conditional expectation,
\[
 \E_{P_\theta}[W\mid T]
 =\frac{\E_P[r_\theta W\mid T]}{\E_P[r_\theta\mid T]}
 =\frac{r_\theta\,\E_P[W\mid T]}{r_\theta}
 =\E_P[W\mid T].
\]
For example, on the two shaded squares the factor $1-\theta$ cancels,
\[
 P_\theta(X=1,Y=-1\mid T=0)
 =\frac{(1-\theta)/4}{(1-\theta)/4+(1-\theta)/4}=\frac12.
\]
Taking $W$ to be any event indicator shows that the conditional law
given $T$ is independent of $\theta$. Thus $T$ is sufficient.

We could have taken out $r_\theta$ just as well given $XY$ alone.
Agreement is itself sufficient. We can merge the two singleton cells
of $T$ without losing sufficiency.

Let $B=\{X=1\}$ and $C=\{Y=1\}$. Whatever one
square gains, the other square in its row or column loses.
\begin{center}
\gridfour[\hit01\hit11]{\ind_B}{1}{1}{0}{0}\qquad
\gridfour[\hit01\hit00]{\ind_C}{1}{0}{1}{0}\qquad
\gridfour[\hit01]{\ind_B\ind_C}{1}{0}{0}{0}
\end{center}
\[
 P_\theta(B)=\tfrac12,\qquad P_\theta(C)=\tfrac12,\qquad
 P_\theta(B\cap C)=\tfrac{1+\theta}{4}.
\]
Each sign is \emph{ancillary}, since its distribution is the same
under every law in the family. The pair is not. Multiplying the two
indicators picks out the very square whose changing probability
neither margin reveals.

We computed the coefficient of this intersection in the direction
$XY$ before introducing a parameter. It gives the rate at which the
probability changes,
\[
 P_\theta(B\cap C)
 =\form_P(\ind_B,\ind_C,1)+\theta\form_P(\ind_B,\ind_C,XY)
 =\tfrac14+\theta\cdot\tfrac14.
\]
Average $r_\theta$ within each diagonal, by row, or by column.
\begin{center}
\gridfour[\hit00\hit11]{\Pi_{XY}r_\theta}{1+\theta}{1-\theta}{1-\theta}{1+\theta}\qquad
\gridfour[\hit01\hit11]{\Pi_X r_\theta}{1}{1}{1}{1}\qquad
\gridfour[\hit01\hit00]{\Pi_Y r_\theta}{1}{1}{1}{1}
\end{center}
Averaging leaves each diagonal unchanged. In each row or column the
terms $+\theta$ and $-\theta$ cancel. For any statistic $Z$,
\[
 \Pi_Z r_\theta=1+\theta\,\E_P[XY\mid Z].
\]
For the statistic $Z$ of Section~\ref{sec:reduction} we used the third symbol to distinguish the two outcomes in the bottom
row. There we know $XY$ exactly. In the top row its conditional mean
is zero.
\begin{center}
\gridfour[\hit01\hit11]{Z}{0}{0}{1}{-1}\qquad
\gridfour[\hit01\hit11]{\E_P[XY\mid Z]}{0}{0}{-1}{1}\qquad
\gridfour[\hit01\hit11]{\Pi_Z r_\theta}{1}{1}{1-\theta}{1+\theta}
\end{center}
The probability of $Z=0$ stays at $1/2$. The probabilities of $Z=1$
and $Z=-1$ are $(1-\theta)/4$ and $(1+\theta)/4$. Thus $Z$ is
neither ancillary nor sufficient. Its distribution varies with
$\theta$, and given $Z=0$ the probability of agreement is still $p$.

\newpage
Suppose we are told whether the signs agree. If they agree,
the original pair was equally likely to be $++$ or $--$.
If they disagree, it was equally likely to be $+-$ or $-+$.
Either way we still have to toss a fair coin to reconstruct
the first sign. Once we have done so, we know the second.

Write $A=XY$. Under every law in our family,
\[
  \E_{P_\theta}[X\mid A]=\E_{P_\theta}[Y\mid A]=0,
  \qquad
  \E_{P_\theta}[XY\mid A]=A.
\]
The two conditional means vanish, so the last expectation
is the conditional covariance of $X$ and $Y$. It tells us
which diagonal contains the observation.
\newcommand{\covplot}[1]{%
\begin{tikzpicture}[scale=1.02]
\def\s{#1}
\draw[black!35,dashed] (-1.35,-1.35) rectangle (1.35,1.35);
\draw[->,black!65] (-1.85,0)--(1.85,0) node[right] {$X$};
\draw[->,black!65] (0,-1.8)--(0,1.8) node[above] {$Y$};
\draw[sea,very thick] (-1.35,{-1.35*\s})--(1.35,{1.35*\s});
\foreach \x/\l in {-1/-,1/+}{
 \foreach \y/\r in {-1/-,1/+}{
 \pgfmathtruncatemacro{\match}{\x*\y*\s}
 \ifnum\match=1
 \fill[sea] ({1.35*\x},{1.35*\y}) circle (3pt);
 \node at ({1.82*\x},{1.35*\y}) {$\l\r$};
 \else
 \draw[fill=white,draw=black!55] ({1.35*\x},{1.35*\y}) circle (2pt);
 \fi}}
\fill (0,0) circle (1.5pt);

\end{tikzpicture}}
\begin{center}
\begin{tabular}{@{}c@{\qquad}c@{}}
Agreement & Disagreement \\[5pt]
\gridfour[\hit01\hit10]{A=1}{1/2}{0}{0}{1/2}&
\gridfour[\hit00\hit11]{A=-1}{0}{1/2}{1/2}{0}\\[10pt]
\covplot{1}&\covplot{-1}\\
$X-Y=0$ & $X+Y=0$\\[8pt]
$\begin{pmatrix}1&1\\1&1\end{pmatrix}$ &
$\begin{pmatrix}1&-1\\-1&1\end{pmatrix}$
\end{tabular}
\end{center}
Below each conditional distribution we have plotted the
two possible values of $(X,Y)$, with $X$ now on the horizontal
axis. The mean is at the origin in both plots. Each sign still
has variance one, so the covariance matrices differ only in
the two off-diagonal entries.

Both matrices have rank one. On agreement the sum takes the
values $2$ and $-2$ while the difference vanishes. On disagreement
the sum vanishes and the difference takes those two values.

Under the uniform law the two diagonals are equally likely.
Averaging the matrices gives the identity. The two conditional
covariances cancel in $\form_P(X,Y,1)=0$. If we use $A$ in
the third argument instead, the two contributions have the
same sign,
\[
 \form_P(X,Y,A)
 =\E_P\!\left[A\,\operatorname{Cov}_P(X,Y\mid A)\right]
 =\E_P[A^2]=1.
\]
\newpage
\section{Completeness}\label{sec:complete}
The sum $T$, the difference $U$ and the product $XY$ are all
sufficient for the probability of agreement. From $XY$ we can
tell which diagonal the observation fell on. The sum also tells us
which agreement occurred. The difference tells us which disagreement.
\begin{center}
\gridfour[\hit01\hit10]{T=X+Y}{2}{0}{0}{-2}\qquad
\gridfour{XY}{1}{-1}{-1}{1}\qquad
\gridfour[\hit00\hit11]{U=X-Y}{0}{2}{-2}{0}
\end{center}
With fair margins the two agreements each have probability $p/2$ and the two
disagreements each have probability $(1-p)/2$.
Consequently $T$ and $U$ have expectation zero for every $p$,
although neither is identically zero.

Try to do the same with a function of $XY$. Assign $a$ to an
agreement and $b$ to a disagreement. For the expectation to vanish
we need
\[
                      pa+(1-p)b=0\qquad(0<p<1).
\]
The only choice is $a=b=0$. This property of $XY$ is called
\emph{completeness}. A statistic is complete if every integrable
function of it with expectation zero throughout the family vanishes
almost surely under every law. Neither $T$ nor $U$ is complete.

We can find all the functions $W$ of the two signs whose expectations
vanish in this way. Substitute $r_\theta=1+\theta XY$ in the tensor,
\[
 \E_\theta W=\form_P(1,r_\theta,W)
 =\form_P(1,1,W)+\theta\form_P(X,Y,W).
\]
Both coefficients must vanish. Thus $W$ is perpendicular to $1$
and to $XY$, or equivalently to the plane spanned by the likelihood
ratios,
\[
 \LR=\operatorname{span}\{r_\theta:-1<\theta<1\}
     =\operatorname{span}\{1,XY\}.
\]
In the basis of Section~\ref{sec:sum}, $T$ and $U$ are both
perpendicular to $\LR$. Thus
\[
 \begin{aligned}
 H_{XY}&=\LR,\\
 H_T&=\LR\oplus\operatorname{span}\{T\},\\
 H_U&=\LR\oplus\operatorname{span}\{U\}.
 \end{aligned}
\]
The only functions of the sum with expectation zero for every $p$
are multiples of $T$. For the difference they are multiples of $U$.

\begin{center}
\begin{tikzpicture}[>=Stealth]
\node at (0,0) {$\LR$};
\node at (6,0) {$H_Z$};
\draw[->,thick,sea] (.44,.12)--(5.54,.12) node[midway,above] {$\Pi_Z$};
\draw[<-,thick,rust] (.44,-.12)--(5.54,-.12) node[midway,below] {$\Pi_{\LR}$};
\end{tikzpicture}
\end{center}
For sufficiency we project each likelihood ratio onto $H_Z$ and
ask that it remain unchanged. For completeness we project in the
opposite direction. Here $Z$ is complete precisely when the only
function of $Z$ projecting to zero in $\LR$ is zero itself.

For example, with $Z=T$ the upper arrow carries $XY$ into $H_T$
unchanged. On the way back, $XY$ again projects to itself, but
the extra direction $T$ projects to zero.

\newpage
Suppose we wish to estimate $p$. The indicator $\widehat p=(1+XY)/2$
is unbiased. Any other unbiased estimator differs from it by a
function with expectation zero for every $p$. Thus if we observe
the sum, all the unbiased estimators of $p$ are of the form
$\widehat p+cT$ for real $c$.
\begin{center}
\gridfour[\hit01\hit10]{\widehat p}{1}{0}{0}{1}\quad
\raisebox{17pt}{$+$}\quad
\gridfour[\hit01\hit10]{cT}{2c}{0}{0}{-2c}\quad
\raisebox{17pt}{$=$}\quad
\gridfour[{\tikzset{x=1.48cm}\hit01\hit10}]{\widehat p+cT}{1+2c}{0}{0}{1-2c}
\end{center}
The change in the estimate on one agreement is offset by the change
on the other. If we retain only $XY$ and reconstruct the signs,
the two adjustments average to zero,
\[
              \E_\theta[\widehat p+cT\mid XY]=\widehat p.
\]
This is Rao--Blackwellization. Completeness tells us in advance
that every unbiased estimator of $p$ must give this same answer
when averaged conditional on $XY$.

Now consider predicting the ancillary sign $X$ from each of two
sufficient statistics. The sum tells us $X$ whenever the signs agree.
Given $XY$ alone, either value of $X$ is equally likely on each
diagonal.
\begin{center}
\gridfour{X}{1}{1}{-1}{-1}\qquad
\gridfour[\hit00\hit11]{\E_\theta[X\mid T]=T/2}{1}{0}{0}{-1}\qquad
\gridfour[\hit01\hit10]{\E_\theta[X\mid XY]}{0}{0}{0}{0}
\end{center}
Both predictions have mean zero for every $p$. We have just seen
why the second must vanish. Sufficiency gives us the same prediction
function for every $p$, and completeness permits only the zero
function. Since $X$ is a sign, its conditional mean determines its
conditional law. Thus $X$ and $XY$ are independent.

\medskip
\noindent\lead{Basu's theorem.} An ancillary statistic is independent
of every boundedly complete sufficient statistic~\cite{ref2}.

Bounded completeness asks for the completeness property only for
bounded functions. Take an event $B$ determined by an
ancillary statistic. Its probability $b$ is the same throughout the
family. Given a sufficient statistic, the conditional probability of
$B$ minus $b$ is a bounded function of that statistic with expectation
zero under every law. Bounded completeness makes it zero, giving
independence.

In our example we can display this independence by labelling the
columns with $XY$ instead of $Y$.
\begin{center}
\newcommand{\byagreement}[5]{%
\gridfour[{\tikzset{x=1.62cm,y=.84cm}\hit01\hit11
 \node[above,font=\small] at (.5,2) {$XY=1$};
 \node[above,font=\small] at (1.5,2) {$XY=-1$};
 \node[left,font=\small] at (0,1.5) {$X=1$};
 \node[left,font=\small] at (0,.5) {$X=-1$};}]{#1}{#2}{#3}{#4}{#5}}
\byagreement{(X,Y)}{++}{+-}{--}{-+}\qquad
\byagreement{P_\theta}{p/2}{(1-p)/2}{p/2}{(1-p)/2}
\end{center}
The row gives the ancillary sign and the column gives the complete
sufficient statistic. Together they recover the other sign,
\[
                         Y=X(XY).
\]
\newpage
\section{Spaces of functions of a statistic}\label{sec:products}
Both the sum and the difference tell us $XY$. Squaring either
one recovers it. Under the uniform law
$T$ and $U$ are centered and $TU=0$, yet
\[
 T^2-2=2XY,\qquad U^2-2=-2XY.
\]
Thus $T$ and $U$ are uncorrelated and their squares are perfectly
negatively correlated. All three coefficients can be read from the tensor,
\[
 \form_P(T,U,1)=0,\qquad \form_P(T,T,XY)=2,\qquad \form_P(U,U,XY)=-2.
\]
We can go a step further and recover the individual cells of $T$.
For instance, to pick out $T=2$, use one factor that vanishes at
$0$ and another that vanishes at $-2$. Scale each to equal one at $2$.
\begin{center}
\gridfour[\hit01]{T/2}{1}{0}{0}{-1}\quad
\raisebox{17pt}{$\times$}\quad
\gridfour[\hit01]{(T+2)/4}{1}{\frac12}{\frac12}{0}\quad
\raisebox{17pt}{$=$}\quad
\gridfour[\hit01]{\ind_{\{T=2\}}}{1}{0}{0}{0}
\end{center}
This time we have obtained the intersection indicator of
Section~\ref{sec:events} by multiplying two functions of the sum.

For a statistic taking more values we need more factors. To pick out
one value, say $a$, include a factor $(T-b)/(a-b)$ for each other
value $b$. At $a$ every factor equals one. Everywhere else one of
the factors vanishes.

For the sum we can write out all three indicators.
\begin{center}
\gridfour[\hit01]{T(T+2)/8}{1}{0}{0}{0}\qquad
\gridfour[\hit00\hit11]{1-T^2/4}{0}{1}{1}{0}\qquad
\gridfour[\hit10]{T(T-2)/8}{0}{0}{0}{1}
\end{center}
To obtain any function $g(T)$, multiply the three arrays by
$g(2),g(0),g(-2)$ respectively and add. Thus any linear space
containing $1,T$ and $T^2$ already contains every function of $T$.

The quarter turn of Section~\ref{sec:sum} replaced $(X-Y)/\sqrt2$ by $XY$,
giving us $T^2=2+2XY$.

More generally, suppose a finite-dimensional space $\V$ contains
$1$ and is closed under multiplication. On a finite sample space
we can do the same calculation for each basis function. Multiplying
the resulting indicators picks out each combination of values of
the basis functions. So $\V$ contains every function of the joint
observation. Its dimension is the number of cells.
Appendix~B gives the argument for an
arbitrary probability space.

In a finite-dimensional space $\V$ of functions with finite fourth
moments, products are square-integrable. Closure under multiplication
means that no product of two members has a component perpendicular
to $\V$. In tensor notation,
\begin{equation}\label{eq:closure}
              \form_P(\V,\V,\V^\perp)=0.
\end{equation}
The zero means that the form vanishes for every choice of three
arguments from the indicated spaces.

\newpage
\section{Completeness and sufficiency under perturbation}\label{sec:sufficiency}
\newcommand{\probabilitytriangle}[5]{%
\begin{tikzpicture}[x=2.52cm,y=2.52cm,>=Stealth,font=\small]
\coordinate (A) at (0,{sqrt(3)*#2});
\coordinate (B) at (0,{sqrt(3)*.5});
\coordinate (C) at (0,{sqrt(3)*#3});
\coordinate (Q) at ({2*#4},{sqrt(3)*#3});
\draw[black!50] (-1,0)--(0,{sqrt(3)})--(1,0)--cycle;
\node[above] at (0,{sqrt(3)}) {$#1=0$};
\node[below] at (-1,0) {$-2$};
\node[below] at (1,0) {$2$};
\node[below,font=\footnotesize] at (0,-.55) {Mean of $#1$};
\draw[sea,dashed] (0,0)--(0,{sqrt(3)});
\draw[sea,thick] (A)--(C);
\draw[rust!85] (A)--(Q)--(B);
\foreach \p/\lab in {A/L,B/P}{
  \fill[sea] (\p) circle(2pt);
  \node[left=2pt,sea] at (\p) {$\lab$};
}
\draw[sea,fill=white] (C) circle(1.7pt) node[left=2pt] {$R$};
\fill[rust] (Q) circle(1.6pt) node[right=2pt] {$Q$};
\draw[black!40] (-.8,-.34)--(.8,-.34);
\foreach \x/\lab in {-.8/{-.06},0/0,.8/.06}{
\draw[black!70] (\x,-.31)--(\x,-.37) node[below,font=\footnotesize] {$\lab$};}
\draw[rust,thick,-{Stealth[length=5pt]}] (0,-.34)--({.8*#4/.015},-.34)
 node[midway,above=1pt] {$#5$};
\draw[sea,fill=white] (0,-.34) circle(1.7pt);
\end{tikzpicture}}
Of the three laws
\[
 L=P-\tfrac18XY,\qquad P,\qquad R=P+\tfrac18XY,
\]
we changed only $R$ in Section~\ref{sec:tie}. Moving $.005$ from
$--$ to $++$ and $.015$ from $-+$ to $+-$ gave us $Q$. The ratio
$r=dQ/dP$ takes four distinct values, $1.52,.56,.44,1.48$.
Thus neither the sum $T=X+Y$ nor the difference $U=X-Y$ is
sufficient for $L,P,Q$.

For the sum, the two disagreements go into the middle column.
For the difference, the two agreements do.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lccc@{}}\toprule
$T$ & $2$ & $0$ & $-2$\\\midrule
$L$ & $.125$ & $.75$ & $.125$\\
$P$ & $.25$ & $.50$ & $.25$\\
$R$ & $.375$ & $.25$ & $.375$\\
$Q$ & $\color{rust}.38$ & $.25$ & $\color{rust}.37$\\\bottomrule
\end{tabular}\hspace{1.24in}%
\begin{tabular}{@{}lccc@{}}\toprule
$U$ & $2$ & $0$ & $-2$\\\midrule
$L$ & $.375$ & $.25$ & $.375$\\
$P$ & $.25$ & $.50$ & $.25$\\
$R$ & $.125$ & $.75$ & $.125$\\
$Q$ & $\color{rust}.14$ & $.75$ & $\color{rust}.11$\\\bottomrule
\end{tabular}
\end{center}
Each row gives a point in a probability triangle. Its position is
the center of mass obtained by placing the three probabilities at
the corresponding vertices. Label the horizontal axis from $-2$
to $2$. The horizontal coordinate is then the mean of the statistic.
We magnify the part near zero below each triangle.
\begin{center}
\probabilitytriangle{T}{.75}{.25}{.005}{.02}\hspace{.48in}%
\probabilitytriangle{U}{.25}{.75}{.015}{.06}
\end{center}
The points $L,P,R$ lie on the vertical median. Hence $T$ itself
has mean zero under all three laws, although it takes the values
$2$ and $-2$ with positive probability.

For the sum, put the heights $g(2)=a$, $g(0)=b$ and $g(-2)=c$
above the three vertices. At any
point inside, $\E[g(T)]$ is the average of these heights weighted
by the three probabilities. At $Q$, for example, the height is
$.38a+.25b+.37c$. The graph is a plane.

Replace $R$ by $Q$. If $g(T)$ has expectation zero under $L$, $P$
and $Q$, its graph has height zero at three points that no longer
lie on a line. These three points determine the horizontal plane
of height zero. In particular $a=b=c=0$, so $T$ is complete.

The same argument applies to $U$. The horizontal displacements
from $R$ to $Q$ are precisely the two tensor entries
\[
 \form_P(1,r,T)=2(.38-.37)=.02,\qquad
 \form_P(1,r,U)=2(.14-.11)=.06.
\]
Any move from $R$ toward $Q$, however small, takes both points
off their medians and gives the likelihood ratio four distinct values.
Both statistics have gained completeness and lost sufficiency.

\newpage
\section{The space spanned by the likelihood ratios}\label{sec:ratio-span}
For $L,P,R$ the likelihood ratios relative to $P$ were
$1-.50XY$, $1$ and $1+.50XY$. They spanned the plane of functions
of $XY$. A single bit telling us whether the signs agreed was
sufficient.

The perturbation from $R$ to $Q$ adds a component perpendicular
to this plane,
\[
 r-(1+.50XY)=.02(2X-Y)=.01T+.03U.
\]
The coefficients explain the two displacements in the triangles of
Section~\ref{sec:sufficiency}. Taking inner products with $T$ and
$U$, each of squared length two, gives $.02$ and $.06$.

The likelihood ratios now span three dimensions. If a three-valued
statistic were sufficient, its space of functions would have to
coincide with this span. Yet $r$ takes four distinct values, so a sufficient
statistic must distinguish all four outcomes. We can see where the fourth dimension comes
from by multiplying two members of the new span. Write
\[
 A=XY,\qquad W=2X-Y,\qquad \LR=\operatorname{span}\{1,A,W\}.
\]
In the plane spanned by $X,Y$, a quarter turn takes $W=2X-Y$
to $V=X+2Y$. Both are perpendicular to $1$ and $A$, so $V$ is
perpendicular to the whole of $\LR$. Any statistic that determines
the ratios also determines $A$ and $W$, and hence their product.
\begin{center}
\gridfour{XY}{1}{-1}{-1}{1}\quad
\raisebox{17pt}{$\times$}\quad
\gridfour{2X-Y}{1}{3}{-3}{-1}\quad
\raisebox{17pt}{$=$}\quad
\gridfour{2Y-X}{1}{-3}{3}{-1}\qquad
\gridfour{V=X+2Y}{3}{-1}{1}{-3}
\end{center}
Corresponding entries in the last two arrays have product $3$.
Thus $\form_P(A,W,V)=3$, so $AW$ has a component along $V$.

Draw the $X,Y$ plane using $U=X-Y$ and $T=X+Y$ as axes.
Then $W=3U/2+T/2$.
Multiplying by $A$ reverses the horizontal component and fixes
the vertical one,
\[
 XY(X-Y)=Y-X,\qquad XY(X+Y)=X+Y.
\]
Thus multiplication by $A$ reflects this plane across the vertical axis.
\begin{center}
\begin{tikzpicture}[x=1.28cm,y=1.28cm,>=Stealth]
\draw[black!55,->] (-3.5,0)--(3.68,0) node[right] {$U$};
\draw[black!55,->] (0,-.43)--(0,3.34) node[above] {$T$};
\draw[black!40,dashed] (-3,1)--(3,1);
\draw[sea,very thick,->] (0,0)--(3,1) node[above] {$2X-Y$};
\draw[sea,very thick,->] (0,0)--(-3,1) node[above] {$2Y-X$};
\draw[rust,very thick,->] (0,0)--(-1,3) node[above left] {$V=X+2Y$};
\draw[black!55] (.24,.08)--(.16,.32)--(-.08,.24);
\draw[rust,dashed,thick] (-3,1)--(-.6,1.8);
\fill[rust] (-.6,1.8) circle(1.6pt);
\node[rust,left] at (-.98,2.15) {$\tfrac35 V$};
\draw[black!55,dashed] (3,1)--(3,0);
\draw[black!55] (2.84,0)--(2.84,.16)--(3,.16);
\node[below] at (3,0) {$3U/2$};
\node[above right] at (0,1) {$T/2$};
\end{tikzpicture}
\end{center}
Since $\ip{AW}{V}_P=3$ and $\|V\|_P^2=5$, the projection of the
reflected arrow onto $V$ is $3V/5$. A sufficient statistic must
therefore retain all four dimensions. The extra direction $V$ is
perpendicular to each likelihood ratio, so it has mean zero under
every law. No sufficient statistic in this experiment is complete.

\newpage
Suppose we observe only the likelihood ratio $r$ and wish to
predict whether both signs are positive. The event $++$ occurs
precisely when $r=1.52$.
\begin{center}
\gridfour[{\hit01\fill[rust!18] (0,0) rectangle (1,1);}]{r}{1.52}{.56}{.44}{1.48}\qquad
\raisebox{17pt}{$\longrightarrow$}\qquad
\gridfour[\hit01]{\ind_{\{r=1.52\}}}{1}{0}{0}{0}
\end{center}
In particular, if we observe $r=.44$, the signs must be $(-,+)$
and the conditional probability of $++$ is zero.

We can express the indicator as a polynomial in $r$, just as we
did for the sum in Section~\ref{sec:products}. Each factor vanishes
at one of the other values of $r$ and equals one at $1.52$,
\[
 \ind_{\{++\}}=
 \frac{r-.56}{1.52-.56}\,
 \frac{r-.44}{1.52-.44}\,
 \frac{r-1.48}{1.52-1.48}.
\]

In Section~\ref{sec:events} the least squares fit of this indicator
using $1,X,Y$ gave $-1/4$ when both signs were negative. Fit it
now under $P$ using all three likelihood ratios. The residual is
perpendicular to $\LR$, hence a multiple of $V=X+2Y$. We have
\[
 \ip{\ind_{\{++\}}}{V}_P=\tfrac14\cdot3,\qquad
 \ip{V}{V}_P=\tfrac14(9+1+1+9)=5.
\]
Thus the error is $(3/4)/5$ times $V$, or $.15V$. The first row
shows the fit using the signs and the second the fit using the ratios.
\begin{center}
\gridfour[\hit01]{\ind_{\{++\}}}{1}{0}{0}{0}\quad
\raisebox{17pt}{$=$}\quad
\gridfour[{\fill[rust!18] (1,0) rectangle (2,1);}]{(1+X+Y)/4}{.75}{.25}{.25}{\color{rust}-.25}\quad
\raisebox{17pt}{$+$}\quad
\gridfour{XY/4}{.25}{-.25}{-.25}{.25}

\medskip
\gridfour[\hit01]{\ind_{\{++\}}}{1}{0}{0}{0}\quad
\raisebox{17pt}{$=$}\quad
\gridfour[{\fill[rust!18] (0,0) rectangle (1,1);}]{\Pi_{\LR}\ind_{\{++\}}}{.55}{.15}{\color{rust}-.15}{.45}\quad
\raisebox{17pt}{$+$}\quad
\gridfour{.15V}{.45}{-.15}{.15}{-.45}
\end{center}
The shaded entry $.44$ in the likelihood ratio table corresponds
to $(-,+)$. Here $V=-1+2=1$, so the least squares prediction of
the indicator from all three likelihood ratios is \mbox{$0-.15(1)=-.15$}. A negative number is not a valid
probability prediction. Conditioning on $r$ alone gave zero.

\newpage
\section{Conclusion}
We seldom think of intersecting two events as multiplying two
random variables. Yet we have already made use of multiplication
when we say that a statistic which determines each event also
determines their intersection. The third argument of $\form_P$
lets us examine the product in any direction we choose. In the
four squares the coefficient of $XY$ in the indicator of two
positive signs gave us the rate at which the probability of that
event changed with the correlation.

We have only begun to explore the geometry of the likelihood ratios themselves. In our last
example, adjoining a single product to their three-dimensional span
gave us every function on the four squares. We would like to know
how much of the space of functions of the likelihood ratios can
be reached by multiplying them two at a time, three at a time,
and so on.
\newpage

\section*{Appendix A. Statistical correspondences}

Each row gives a statistical condition equivalent to
\[
 \form_P(F,G,H)=\E_P[FGH]=0.
\]
Read the three entries across the row as $F,G,H$. A space in
any column means that the equality must hold for every member
of that space.

Throughout Appendix~A the sample space is finite and every outcome
has positive probability. Let $\V$ be any linear subspace of $L^2(P)$
and $\V^\perp$ its orthogonal complement under $P$. For a statistic
$Z$, write $H_Z$ for the space of functions of $Z$ and $H_Z^0$
for those with mean zero under $P$. We write $X_0=X-\E_P X$
for the centered version of any variable $X$.

\vspace{.7\baselineskip}
\begin{center}
\comparison{law}{Statistics under one law}
\smallskip
\renewcommand{\arraystretch}{1.36}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.51\linewidth}ccc@{}}
\toprule
Condition & \multicolumn{3}{c@{}}{Arguments of $\form_P$}\\
\cmidrule(l){2-4}
& First & Second & Third\\
\midrule
$\E_P W=0$ & $1$ & $1$ & $W$\\
$X$ and $Y$ are orthogonal & $1$ & $X$ & $Y$\\
$X$ and $Y$ are uncorrelated & $1$ & $X_0$ & $Y_0$\\
$X$ and $Y$ are independent & $1$ & $H_X^0$ & $H_Y^0$\\
\midrule
$\E_P[W\mid Z]=0$ & $1$ & $H_Z$ & $W$\\
$M=\E_P[W\mid Z]$, given $M\in H_Z$ & $1$ & $H_Z$ & $W-M$\\
$W$ is a function of $Z$ & $1$ & $W$ & $H_Z^\perp$\\
$XY$ is a function of $Z$ & $X$ & $Y$ & $H_Z^\perp$\\
\midrule
$XY\in\V$ & $X$ & $Y$ & $\V^\perp$\\
$XW\in\V$ for every $W\in\V$ & $X$ & $\V$ & $\V^\perp$\\
$\V=H_Z$ for some $Z$, given $1\in\V$ & $\V$ & $\V$ & $\V^\perp$\\
\bottomrule
\end{tabular*}
\end{center}
\vspace{.85\baselineskip}

For instance, the sum $T=X+Y$ and difference $U=X-Y$ of the
two independent fair signs are uncorrelated. For independence we would have to get zero for \emph{every} pair
of centered functions of $T$ and $U$. Taking the centered squares gives
\[
 \form_P(1,T^2-2,U^2-2)=\form_P(1,2XY,-2XY)=-4.
\]

The row for $XY\in\V$ tests a single product. In the last we allow both factors
to range over $\V$, so the test says that $\V$ is closed under
multiplication. Section~\ref{sec:products} gives the construction of $Z$.

\medskip
The conditional mean row gives a useful correspondence between
variance and squared distance. For $M=\E_P[W\mid Z]$ the residual
$W-M$ is perpendicular to $M-\E_P M$, so
\[
 \operatorname{Var}_P W-\operatorname{Var}_P M
 =\|W-M\|_P^2=\form_P(1,W-M,W-M).
\]
This is the variance reduction in the Rao--Blackwell theorem.
In Section~\ref{sec:complete} we estimated the probability of agreement
$p$ by $\widehat p=(1+XY)/2$. Conditioning the unbiased estimator
$\widehat p+cT$ on $XY$ removes $cT$, whose squared length is $4pc^2$.

\newpage
Let $P$ be one of a family of laws $P_\theta$ and put
$\LR=\operatorname{span}\{r_\theta\}$, where $r_\theta=dP_\theta/dP$.
To test orthogonality under $P_\theta$ we have
\[
 \E_\theta[XY]=\form_P(r_\theta,X,Y).
\]
Thus in the second row of Table~\ref{tab:law} we can replace $1$
by $\LR$ to test orthogonality under every law in the family.
The same substitution works for a common conditional mean.

\vspace{.7\baselineskip}
\begin{center}
\comparison{family}{Statistics for a family of laws}
\smallskip
\renewcommand{\arraystretch}{1.36}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.51\linewidth}ccc@{}}
\toprule
Condition & \multicolumn{3}{c@{}}{Arguments of $\form_P$}\\
\cmidrule(l){2-4}
& First & Second & Third\\
\midrule
$\E_\theta W=0$ for every $\theta$ & $\LR$ & $1$ & $W$\\
$\E_\theta W$ is constant in $\theta$ & $\LR$ & $1$ & $W_0$\\
$\E_\theta[XY]=0$ for every $\theta$ & $\LR$ & $X$ & $Y$\\
$\E_\theta[W\mid Z]=0$ for every $\theta$ & $\LR$ & $H_Z$ & $W$\\
$M=\E_\theta[W\mid Z]$ for all $\theta$, given $M\in H_Z$ & $\LR$ & $H_Z$ & $W-M$\\
\midrule
$Z$ is ancillary & $\LR$ & $1$ & $H_Z^0$\\
$Z$ is sufficient & $\LR$ & $1$ & $H_Z^\perp$\\
$Z$ is sufficient & $\LR$ & $H_Z$ & $H_Z^\perp$\\
\midrule
A complete sufficient statistic exists & $\LR$ & $\LR$ & $\LR^\perp$\\
\bottomrule
\end{tabular*}
\end{center}
\vspace{.85\baselineskip}

The two entries for sufficiency agree because if every $r_\theta$
is a function of $Z$, so is its product with any other function of
$Z$. The second entry says that the functions of $Z$ and the
directions discarded under $P$ remain perpendicular under every
$P_\theta$.

For completeness we have to ask which functions of $Z$ pass the
first test in Table~\ref{tab:family}. Only the zero function may do so.
Thus
\[
\begin{array}{ll}
 Z\text{ is complete} & H_Z\cap\LR^\perp=\{0\},\\[3pt]
 Z\text{ is sufficient} & \LR\subseteq H_Z,\\[3pt]
 Z\text{ is complete and sufficient} & \LR=H_Z.
\end{array}
\]
The last rows of the two tables agree on taking $\V=\LR$,
since $1$ is the likelihood ratio of $P$ itself. In the agreement
family $\LR=H_{XY}$. In Section~\ref{sec:ratio-span}, on the other hand,
we found $A=XY$ and $W=2X-Y$ in $\LR$, with $V=X+2Y$
perpendicular to $\LR$. Since $\form_P(A,W,V)=3$, the last row
rules out a complete sufficient statistic.

\medskip
For the score, the squared distance in the variance calculation
following Table~\ref{tab:law} measures the loss of Fisher information.
Suppose the probabilities are differentiable in a scalar parameter
and put $s_\theta=\partial_\theta\log r_\theta$.
Differentiating the probability of a cell $C$ of $Z$ gives
\[
 \partial_\theta\log P_\theta(C)
 =\frac{\form_P(r_\theta,\ind_C,s_\theta)}
        {\form_P(r_\theta,\ind_C,1)}
 =\E_\theta[s_\theta\mid C].
\]
Thus at each $\theta$ the score based on $Z$ is the projection
of $s_\theta$ onto $H_Z$ under $P_\theta$. The squared length
of the residual under that law is the information lost.

\newpage
\section*{Appendix B. Projections on a general probability space}

\noindent\emph{Functions of a finite-valued statistic.}\enspace
The construction in Section~\ref{sec:products} requires only that
the basis functions take finitely many values. If $\V\subset L^2(P)$ has dimension $k$,
contains $1$ and is closed under multiplication, the $k+1$ functions $1,W,\ldots,W^k$
are linearly dependent for every $W\in\V$. Thus $W$ takes its
values almost surely among the roots of a nonzero polynomial of
degree at most $k$. Attal and \'Emery~\cite[p.~273]{ae} use the same
argument to establish finite support. Each basis function is therefore finite-valued
up to a null set, and the cell construction of Section~\ref{sec:products}
applies unchanged. Thus $\V=H_Z$ for a finite-valued $Z$.
The indicators of the cells of positive probability form a basis
of $\V$, so there are exactly $k$ such cells.
Orthogonal projection onto $\V$ is conditional expectation given $Z$.

Conversely, for finite-valued $Z$, $H_Z$ contains $1$ and is closed
under multiplication. If $\V\subset L^4(P)$, each product of two
members of $\V$ lies in $L^2(P)$. Since $\V$ is finite-dimensional,
the product belongs to $\V$ precisely when it is perpendicular to
$\V^\perp$. Thus closure under multiplication is equivalent to
$\form_P(\V,\V,\V^\perp)=0$.

\medskip
\noindent\emph{Likelihood ratios.}\enspace
We now start with a family of laws $P_\theta$ having the same
null sets on an arbitrary sample space. Take one member $P$ as
reference, suppose $r_\theta=dP_\theta/dP\in L^2(P)$ and put
$\LR=\operatorname{span}\{r_\theta\}$. For $X\in L^2(P)$,
\[
 \E_\theta X=\form_P(1,r_\theta,X)=\ip{r_\theta}{X}_P.
\]
Thus the functions with mean zero under every law are precisely
those perpendicular to $\LR$.

For a statistic $Z$, write $P_\theta^Z,P^Z$ for the induced laws
and $\Pi_Z$ for conditional expectation given $Z$ under $P$.
As in Section~\ref{sec:ratio}, the likelihood ratio based on $Z$
is the projection
\begin{equation}\label{eq:ratio}
 \frac{dP_\theta^Z}{dP^Z}(Z)=\Pi_Z r_\theta,
\end{equation}
since both sides integrate to $P_\theta(B)$ over every $B\in\sigma(Z)$.
By the likelihood-ratio criterion of Halmos and Savage~\cite[Cor.~2]{ref1},
$Z$ is sufficient precisely when this projection leaves every
$r_\theta$ unchanged.

Here $H_Z$ denotes the square-integrable functions of $Z$ under
$P$. If $Z$ takes finitely many values, all its functions are
bounded and we may test completeness against the whole of $H_Z$.

\medskip
\noindent\emph{Complete sufficiency.}\enspace
For finite-valued $Z$, sufficiency gives $\LR\subseteq H_Z$. Any extra direction in
$H_Z$ perpendicular to $\LR$ gives a nonzero function of $Z$
with mean zero throughout the family. Completeness rules out
every such direction. Conversely, if $H_Z=\LR$, it contains
all the ratios and only its zero vector is perpendicular to them all.

Apply the construction above to $\V=\LR$.
Since $P$ belongs to the family, $1\in\LR$. If $\LR$ is
finite-dimensional and contained in $L^4(P)$, a finite-valued
complete sufficient statistic exists precisely when
\begin{equation}\label{eq:complete}
                    \boxed{\form_P(\LR,\LR,\LR^\perp)=0.}
\end{equation}
Farrell~\cite{ref3} related bounded completeness to $L^1$-density of the likelihood-ratio span. Hallin, Werker and Zhou~\cite{ref4} revisit that result. For the experiment induced by a finite-valued sufficient statistic, density reduces to equality of finite-dimensional spaces.

\newpage
\begin{center}
\emph{Recognizing a conditional expectation}
\end{center}
Let $\Pi$ be an orthogonal projection on real $L^2(P)$ fixing $1$,
with range $\V$. For each event $A$ write
\[
 p_A=\Pi\ind_A,\qquad v_A=p_A-p_A^2,\qquad
 e(A)=\|\ind_A-p_A\|_P^2=\E_P v_A.
\]
We can recognize conditional expectation even if we see only the
mean squared errors $e(A)$. The equivalence of (1) and (2) below
is Bahadur's positivity criterion~\cite[Cor.~2]{bahadur}.
For the lattice argument see \v{S}id\'ak~\cite[Thm.~3]{sidak}.

\medskip
\resulthead{proposition}{positive}{Proposition~\theproposition}
The following conditions are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item $\Pi$ is conditional expectation given a sub-$\sigma$-algebra.
\item $v_A\ge0$ almost surely for every $A$, or equivalently $0\le p_A\le1$.
\item $v_A\in\V$ for every $A$.
\item $e(A\cup B)\le e(A)+e(B)$ for all disjoint $A,B$.
\item For every $A$, $(\ind_A-p_A)^2\in L^2(P)$ and
$\Pi((\ind_A-p_A)^2)=v_A$.
\end{enumerate}

\emph{Proof.} Conditional expectation gives (2) and (5) by
\eqref{eq:indicator-variance}, and (5) gives (3).
For disjoint events $p_{A\cup B}=p_A+p_B$, so
\begin{equation}\label{eq:variance-product}
 2p_Ap_B=v_A+v_B-v_{A\cup B}.
\end{equation}
Taking expectations gives
\[
 e(A)+e(B)-e(A\cup B)=2\ip{\ind_A}{p_B}_P.
\]
Thus (2) implies (4). Conversely, (4) makes this inner product
nonnegative for disjoint events. For $A=B$ it is $\|p_B\|_P^2$.
Splitting overlapping events into their common and separate parts
gives nonnegativity for all pairs. Take $A=\{p_B<0\}$ to obtain
$p_B\ge0$, and apply this to $B^c$ to get $p_B\le1$.

Under (2), $\Pi$ preserves nonnegativity by approximation with
simple functions. For $U\in\V$ we have $\Pi|U|\ge|\Pi U|=|U|$
with equal means. Hence $\V$ contains $|U|$ and is closed under
maxima and minima. The events whose indicators belong to $\V$
form a $\sigma$-algebra $\mathcal G$ by complements, finite unions
and $L^2$ limits. Since $\min(1,n(U-t)^+)$ tends in $L^2$ to
$\ind_{\{U>t\}}$, every $U\in\V$ is $\mathcal G$-measurable.
Simple functions give the reverse inclusion, so $\V=L^2(\mathcal G)$.

Finally assume (3). The projections of simple functions form a
dense subspace $\mathcal D$ of $\V$. Since $p_A^2=p_A-v_A$,
\eqref{eq:variance-product} gives $UV\in\V$ for $U,V\in\mathcal D$
by writing the simple functions on a common partition. For simple
$Y$,
\[
 \ip{YU}{V}_P=\ip{Y}{UV}_P=\ip{\Pi Y}{UV}_P=\ip{(\Pi Y)U}{V}_P.
\]
Thus $\Pi(YU)=(\Pi Y)U$ by density, since $(\Pi Y)U\in\V$.
Approximate $U\in\V$ in $L^2$ by members of $\mathcal D$ and
bounded $Y$ uniformly by simple functions. The left side converges
in $L^2$ and the right in $L^1$ by Cauchy--Schwarz. The limits
agree, so the right side belongs to $L^2$. With $U=\Pi X$ we have
\eqref{eq:averaging}, so Rota's theorem gives (1).
\hfill$\square$

In particular, if $X,Y\in\V$ and $XY\in L^2(P)$ but $XY\notin\V$,
some projected indicator must be negative on a set of positive probability.
Indeed, (1) fails since $XY$ would otherwise be measurable for the
same sub-$\sigma$-algebra as $X$ and $Y$. Thus (2) fails for some $A$.
If $p_A>1$ on a set of positive probability, use $p_{A^c}=1-p_A$.

\bigskip
\noindent\textit{Lean formalization.}\enspace
The finite partition criterion, Proposition~1 and the criterion for
finite complete sufficiency in Appendix~B have been proved in Lean.
In the last result, $\LR$ is still assumed
finite-dimensional and contained in $L^4(P)$, but the assumption
of common null sets is weakened to $P_\theta\ll P$ for every
$\theta$. The statistic can be chosen to take exactly $\dim\LR$
values of positive probability. The proofs are in \emph{Geometry of
Information}, v0.1.0 (\href{https://doi.org/10.5281/zenodo.25883252}{doi:10.5281/zenodo.25883252}).

\newpage
\section*{Research methodology and use of artificial intelligence}

This investigation began because the author was cold and wanted to
make his inexpensive thermal imaging camera work better. The camera
had very little memory, and the author had in mind some rather
elaborate algorithms. He began to wonder whether the algebraic
structure of a statistical problem could tell us how much of the
data we could afford to discard. His previous work applying ideas
from the theory of computation to problems in probability,
together with recent advances in algebraic tensor geometry,
suggested an approach.

The author pursued this question through an extended dialogue with
generative AI systems, principally OpenAI's GPT-6.3 Astra, including
work conducted through Codex. The author developed the statistical
formulation of the problem and directed the investigation.

Part of the author's purpose in writing this paper was to understand
the mathematics better himself. He found it helpful to look for a
simple statistical experiment in which he could work out the details
and, if possible, draw a picture. By keeping the same four outcomes
through successive changes of statistic and of probability law, he
could follow the product $XY$ from the intersection of two events
to the likelihood ratios of a family of distributions.

One difficulty in finishing this paper was the frequency with which
attempts to simplify the exposition suggested new research problems.
The investigation of the two fair signs, for example, was nearly
complete when the author asked how much of the geometry depended
on their fairness. The answer eventually involved a regular pentagon.

The contribution of AI was substantial. It included mathematical
exploration, the formulation of conjectures and theorems, the
development of proofs, the investigation of alternative arguments,
computational experiments, the preparation of diagrams, formalization
in Lean, and the drafting and revision of the manuscript.

The author examined the proposed arguments and revised the manuscript
in detail. He assumes full responsibility for the mathematical
content, interpretation, and presentation of this work.
\end{document}